\documentclass[a4paper,USenglish]{lipics-v2021}
\hideLIPIcs
\usepackage{mathtools,microtype,needspace,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\newcommand{\WECA}{\textnormal{\textsc{Weighted Edge Connectivity Augmentation}}}
\newcommand{\WVCA}{\textnormal{\textsc{Weighted Vertex Connectivity Augmentation}}}
\newcommand{\WDACA}{\textnormal{\textsc{Weighted Directed Arc Connectivity Augmentation}}}
\newcommand{\WDVCA}{\textnormal{\textsc{Weighted Directed Vertex Connectivity Augmentation}}}
\newcommand{\NO}{\textnormal{\texttt{NO}}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\plus}[1]{\bigl[#1\bigr]_+}
\newcommand{\ports}{\mathcal{P}}
\newcommand{\Del}{\mathcal{I}}
\newcommand{\vol}{\widehat{f}}
\newcommand{\solve}{\textnormal{\textsc{Solve}}}
\newcommand{\marklinks}{\textnormal{\textsc{Mark}}}
\definecolor{baseblue}{HTML}{205678}
\definecolor{added}{HTML}{A13421}
\newcommand{\stephead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\defproblemx}[6]{%
  \par\medskip\noindent
  \begingroup
  \setlength{\fboxsep}{5pt}%
  \renewcommand{\arraystretch}{1.14}%
  \fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \begin{tabularx}{\linewidth}{@{}>{\bfseries}l@{\hspace{1.15em}}>{\raggedright\arraybackslash}X@{}}
      \multicolumn{2}{@{}l@{}}{\makebox[\linewidth][l]{\textsc{#1}\hfill#3}}\\[2pt]
      #5 & #2\\
      #6 & #4
    \end{tabularx}
  \end{minipage}}%
  \endgroup\par\medskip}

\newcommand{\defmyproblem}[4]{\defproblemx{#1}{#2}{\textbf{Parameter}~#3}{#4}{Input}{Task}}

\title{Weighted Connectivity Augmentation is FPT}
\titlerunning{Weighted Connectivity Augmentation is FPT}
\author{Shivesh K. Roy}
  {Chennai Mathematical Institute, India \and \url{https://sites.google.com/view/shiveshroy}}
  {roykumarshivesh@gmail.com}{https://orcid.org/0000-0003-0896-3437}{}
\authorrunning{S. K. Roy}
\Copyright{Shivesh K. Roy}

\AtBeginDocument{\hypersetup{
		pdfauthor={Shivesh K. Roy},
		pdfsubject={Parameterized graph algorithms},
		pdftitle={Weighted Connectivity Augmentation is FPT},
		bookmarksopen=false,
		bookmarksdepth=2
}}


\begin{document}
\nolinenumbers
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\maketitle
\makeatletter\let\@oddfoot\@empty\makeatother

\begin{abstract}
In \textsc{Weighted Edge (Vertex) Connectivity Augmentation}, we
are given an undirected graph $G$, a set $L$ of missing edges of
$G$ called links, a weight for each link, and two nonnegative
integers $k$ and $\lambda$. The task is to add at most $k$ links
of minimum total weight to make $G$ $\lambda$-edge-connected
($\lambda$-vertex-connected). Korhonen and Thorup [FOCS,~2026]
gave fixed-parameter algorithms for the unweighted problems
parameterized by $k$ and $k+\lambda$, respectively. They asked
whether their results extend to links of arbitrary weight.

We answer this question affirmatively for both problems with
$k$ as the only parameter. Our deterministic algorithms run in
time $2^{O(k\log k)}N^{O(1)}$ for edge connectivity and
$2^{O(k^2)}N^{O(1)}$ for vertex connectivity, where $N$ is the
input length. The first bound matches the dependence on $k$ in
the unweighted edge connectivity algorithm of Korhonen and Thorup.

For edge connectivity, we divide paths of a Gomory--Hu tree into
segments so that every cut of size less than $\lambda$ splits at
most one segment. We use interval covers to reduce the choice of
links to a minimum-weight problem on paths and cycles. For vertex
connectivity, we use a layered linear program to select a small
set of links for branching. A counting argument on a forest shows
that this set contains a link of an optimum completion whenever
we still need to add links and a feasible completion exists.

We also obtain deterministic $2^{O(k^2)}N^{O(1)}$-time algorithms
for weighted directed arc and vertex connectivity augmentation.
We achieve this by reducing both problems to weighted undirected 
vertex-connectivity augmentation while preserving the number and 
total weight of the chosen links.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider the path $a,b,c,d$ in Figure~\ref{fig:path}. Suppose we
want to make the path $2$-edge-connected. Adding the link $ad$
suffices. In fact, $ad$ is the only link which by itself suffices,
as we need to increase the degrees of both $a$ and $d$.
Suppose now that the weight of $ad$ is $7$ and the weights of $ac$
and $bd$ are $1$ each. If we are allowed to add two links, we
would prefer to add $ac$ and $bd$. The resulting graph contains the
cycle $a,b,d,c,a$. Thus, the same example works if we require
$2$-vertex-connectivity.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.03cm,y=1cm,every node/.style={font=\small},
  dot/.style={circle,draw=baseblue,fill=white,inner sep=1.7pt,minimum size=15pt},
  link/.style={draw=added,thick,dashed}]
\foreach \dx/\id in {0/l,5.9/r}{
 \begin{scope}[shift={(\dx,0)}]
 \draw[baseblue,thick] (0,0)--(3.9,0);
 \foreach \x/\v in {0/a,1.3/b,2.6/c,3.9/d}
   \node[dot] (\id\v) at (\x,0) {$\v$};
 \end{scope}}
\draw[link] (la) to[bend left=37] node[above,text=added] {$7$} (ld);
\draw[link] (ra) to[bend left=40] node[above,text=added] {$1$} (rc);
\draw[link] (rb) to[bend right=40] node[below,text=added] {$1$} (rd);
\node at (1.95,-1.36) {$k=1$};
\node at (7.85,-1.36) {$k=2$};
\end{tikzpicture}
\caption{The solid edges form the input graph. The dashed edges
are the links selected for the two budgets. The number next to a
link is its weight.}\label{fig:path}
\end{figure}

In general, we are given a simple undirected graph $G$ and a set
$L\subseteq\binom{V(G)}{2}\setminus E(G)$ of links. For $X\subseteq L$,
we denote by $G+X$ the graph obtained from $G$ by adding the links
in $X$. We write $w(X)=\sum_{e\in X}w(e)$. We use $n=|V(G)|$ and
denote by $N$ the number of bits in the input. Each weight is a
rational number given by its numerator and a positive denominator
in binary.

A graph is $\lambda$-edge-connected if, after deleting fewer than
$\lambda$ edges, every two vertices are connected. Similarly, it
is $\lambda$-vertex-connected if, after deleting fewer than
$\lambda$ vertices, every two remaining vertices are connected.
We discuss the convention requiring at least $\lambda+1$ vertices
in Section~\ref{sec:setup}. We first define the two undirected problems.

\Needspace{9\baselineskip}
\defmyproblem{Weighted Edge Connectivity Augmentation}
{A graph $G$, a link set $L$, weights $w:L\to\mathbb Q$
and nonnegative integers $k,\lambda$.}
{$k$}
{Find a set $X\subseteq L$ of minimum weight such that $|X|\le k$
and $G+X$ is $\lambda$-edge-connected, or report that no such set exists.}

\Needspace{9\baselineskip}
\defmyproblem{Weighted Vertex Connectivity Augmentation}
{A graph $G$, a link set $L$, weights $w:L\to\mathbb Q$
and nonnegative integers $k,\lambda$.}
{$k$}
{Find a set $X\subseteq L$ of minimum weight such that $|X|\le k$
and $G+X$ is $\lambda$-vertex-connected, or report that no such set exists.}

Even if all links have weight one, both problems are NP-hard
for $\lambda=2$. Indeed, given an instance of \textsc{Hamiltonian
Cycle}~\cite{karp} on $n\ge3$ vertices, take $G$ to be the edgeless
graph on these vertices, let the edges of the instance be the
links and put $k=n$. A Hamiltonian cycle is a feasible solution
for either problem. Conversely, either connectivity requirement
implies that the resulting graph is connected and has minimum
degree at least two. Since we have at most $n$ edges, every
vertex has degree two. Thus the chosen links form a Hamiltonian
cycle.

\subsection{Related work and our results}\label{sec:related}

\stephead{When all edges are available.}
Eswaran and Tarjan~\cite{et} studied the minimum number of edges
needed to make a graph $2$-edge-connected or $2$-vertex-connected.
The vertex version was also studied by Plesn\'ik~\cite{plesnik}
and Rosenthal and Goldner~\cite{rg}. Hsu and
Ramachandran~\cite{hr} gave a linear-time algorithm for this
problem, correcting the earlier algorithm of Rosenthal and Goldner.

For an arbitrary target $\lambda$, Watanabe and
Nakamura~\cite{wn} characterized the minimum number of edges needed
to make a graph $\lambda$-edge-connected when parallel edges are
allowed. See also Frank~\cite{frank}. Bencz\'ur and Karger~\cite{bk}
and Cen, Li and Panigrahi~\cite{clp} studied faster algorithms for
this problem. For vertex connectivity, Jackson and
Jord\'an~\cite{jj} showed that finding a smallest augmentation
is fixed-parameter tractable (FPT) parameterized by $\lambda$.
V\'egh~\cite{vegh} gave a polynomial-time algorithm for increasing
the vertex connectivity by one when every missing edge is
available. His result also allows weights of the form
$w(uv)=c(u)+c(v)$ for nonnegative costs on the vertices.

\stephead{Minimum weight without a bound on the number of links.}
Suppose we are given a set of links with nonnegative weights and
we want to minimize the total weight of the links added.
Eswaran and Tarjan~\cite{et} showed that the weighted decision
versions of both problems are NP-complete already for $\lambda=2$.
Frederickson and Ja'Ja'~\cite{frederickson} showed that the hardness
persists even when the input graph is connected and gave
constant-factor approximation algorithms.

For edge connectivity and an arbitrary target $\lambda$, a
$2$-approximation follows from Jain's algorithm for the
\textsc{Generalized Steiner Network} problem~\cite{jain}.
Indeed, in $G+L$ assign cost zero to the edges of $G$ and require
$\lambda$ edge-disjoint paths between every pair of vertices.
Every feasible augmentation together with $G$ gives a feasible
network of the same cost. Conversely, we can add back all omitted
edges of $G$ at no cost and keep only the selected links.

For increasing edge connectivity by one, Byrka, Grandoni and
Jabal Ameli~\cite{bga} obtained an approximation ratio below two
for unit costs. For arbitrary nonnegative costs, Traub and
Zenklusen~\cite{tz} gave a $(1.5+\epsilon)$-approximation for
every fixed $\epsilon>0$. When $G$ is a tree and $\lambda=2$,
the problem is known as \textsc{Weighted Tree Augmentation}.
For this special case, Cohen-Addad et al.~\cite{cdks} gave a
randomized approximation algorithm with ratio below $1.49$.
For increasing vertex connectivity by one, Belgi and
Nutov~\cite{bn} gave a $17/3$-approximation for undirected graphs.

In all these approximation results there is no separate bound on
the number of links that we may add. In Figure~\ref{fig:path},
for instance, even an optimum solution without this bound uses
two links and is infeasible when $k=1$.

\stephead{Parameterized algorithms for a prescribed set of links.}
Suppose first that the input graph is connected, $\lambda=2$
and all links have weight one. Guo and Uhlmann~\cite{gu} observed
that a result of Nagamochi~\cite{nag} on \textsc{Tree Augmentation}
implies fixed-parameter tractability for edge connectivity
parameterized by $k$. They also gave kernels with $O(k^2)$ vertices
and links for both edge and vertex connectivity under these
assumptions.

Marx and V\'egh~\cite{mv} studied the problem of increasing the
edge connectivity of a graph from $\lambda-1$ to $\lambda$ by
adding at most $k$ links of minimum total cost. They showed that
the problem is fixed-parameter tractable parameterized by $k$.
For $\lambda=2$, they also obtained FPT algorithms for edge
connectivity when the graph is disconnected and for vertex
connectivity when the graph is connected. For increasing edge
connectivity by one, Basavaraju et al.~\cite{basavaraju} obtained
a running time of $9^k N^{O(1)}$.

For vertex connectivity, Nutov~\cite{nutov} studied the minimum-cost
problem of increasing the connectivity from two to three. He gave
an algorithm running in time $9^p N^{O(1)}$, where $p$ is the
size of an optimum solution. In our formulation the budget $k$
is given as part of the input, and we minimize the weight over
solutions of size at most $k$. For $\lambda=2$ and a possibly
disconnected input graph, Koana and Kumabe~\cite{kk} gave a
deterministic $O^*(36^k W)$-time
algorithm for integer weights in $\{1,\ldots,W\}$. Here $O^*$
suppresses polynomial factors in the input length.

For unweighted links, Carmesin and Ramanujan~\cite{cr} gave a
$2^{O(k\log k)}n^{O(1)}$-time algorithm for vertex connectivity
when $\lambda\le4$, without any assumption on the initial
connectivity. Korhonen and Thorup~\cite{kt} removed the restriction
on $\lambda$. For arbitrary initial connectivity, they obtained
running times of $2^{O(k\log k)}n^{O(1)}$ for edge connectivity
and $2^{O(k\log(k+\lambda))}n^{O(1)}$ for vertex connectivity.
They asked whether the vertex version is FPT parameterized by
$k$ alone and whether their algorithms extend to weighted links.
They suggested applying their irrelevancy lemmas separately to
each weight class when the weights are positive integers bounded
by a function of the parameters. With arbitrary weights this
would give no bound in terms of the parameters on the number
of classes, even for links incident to the same vertex.

In our earlier work~\cite{unweighted-vertex}, we answered the
first question by giving a $2^{O(k\log k)}n^{O(1)}$-time algorithm
for unweighted vertex connectivity augmentation. In that proof,
we represented disjoint paths by matchings using an idea related
to the construction of Ingleton and
Piff~\cite{ip}. It suffices there to find a link belonging to a
solution of minimum cardinality. As Figure~\ref{fig:path} shows,
a minimum-weight solution may avoid every such link.

\stephead{The number of edges deleted.}
One can also start with $G+L$ and ask which links to delete.
Bang-Jensen et al.~\cite{bj} studied algorithms parameterized by
the number of edges deleted while preserving a connectivity
requirement. In our setting every edge of $G$ must be retained
and at least $|L|-k$ links must be deleted. Even when $k$ is
fixed, this number can be arbitrarily large.

\stephead{Directed graphs.}
If every missing arc is available, Frank and Jord\'an~\cite{fj}
and V\'egh and Bencz\'ur~\cite{vb} gave polynomial-time algorithms
for finding a smallest augmentation to a prescribed vertex
connectivity. Frank and Jord\'an~\cite{fjtwo} also studied
the case of increasing the vertex connectivity from one to two,
and Frank and V\'egh~\cite{fv} gave an algorithm for increasing
it by one. When only prescribed arcs can be added and
$\lambda=1$, the problem is \textsc{Strong Connectivity
Augmentation}. Klinkby, Misra and Saurabh~\cite{kms} gave an
FPT algorithm parameterized by $k$ that also allows a bound on
the total weight. Koana and Kumabe~\cite{kk-strong} obtained a
single-exponential dependence on $k$.

For arbitrary $\lambda$, we studied the unweighted directed arc and
vertex connectivity augmentation problems in our earlier
work~\cite{unweighted-directed}. Lando and
Nutov~\cite{ln} related directed vertex connectivity to undirected
vertex connectivity. Their construction replaces an $n$-vertex
digraph by two cliques of size $n$ and increases the target from
$\lambda$ to $n+\lambda$. For instance, the factor
$(k+\lambda)^{O(k)}$ in the unweighted vertex connectivity
algorithm of Korhonen and Thorup~\cite{kt} becomes
$(k+n+\lambda)^{O(k)}$ after this reduction. This bound does
not establish fixed-parameter tractability parameterized by $k$.
Our algorithm for \WVCA\ has no dependence on $\lambda$ in the
exponential factor.

\Needspace{12\baselineskip}
\stephead{Our results.}
We give deterministic algorithms for both undirected problems.
We make no assumption on the initial connectivity of $G$. In
particular, the input graph may be disconnected and $\lambda$
is part of the input.

\begin{theorem}\label{thm:edge}
\WECA\ can be solved by a deterministic algorithm in time $2^{O(k\log k)}N^{O(1)}$.
\end{theorem}

\begin{theorem}\label{thm:vertex}
\WVCA\ can be solved by a deterministic algorithm in time $2^{O(k^2)}N^{O(1)}$.
\end{theorem}

Both algorithms return a set of links of minimum total weight
among all feasible sets of size at most $k$, or report that no
such set exists. Theorem~\ref{thm:edge} matches the dependence
on $k$ of Korhonen and Thorup~\cite{kt} for unweighted edge
connectivity. Theorem~\ref{thm:vertex} allows arbitrary link
weights with no dependence on $\lambda$ in the exponential factor.

\stephead{Our results for digraphs.}
Suppose now that the input is a digraph $D$ and the links are
missing arcs of $D$. Again, we want to add at most $k$ links of
minimum total weight. In \WDACA, we require $\lambda$ pairwise
arc-disjoint directed paths from $u$ to $v$ for every ordered pair
of distinct vertices $u,v$. In \WDVCA, we require $\lambda$
distinct, pairwise internally vertex-disjoint directed paths
for each such pair.

In Section~\ref{sec:directed}, we use Theorem~\ref{thm:vertex}
to solve both directed problems in deterministic time
$2^{O(k^2)}N^{O(1)}$ (Corollaries~\ref{cor:directed-vertex}
and~\ref{cor:directed-arc}). We make no assumption on the initial
connectivity of $D$.

\subsection{Our approach}\label{sec:idea}

Suppose we know that some solution contains a link $e$. Can we
choose $e$ and decrease the budget by one? For the decision
problem this is sufficient. For the weighted problem we may
lose every optimum solution. For instance, in
Figure~\ref{fig:path} with $k=2$, the link $ad$ by itself gives
a solution. Choosing it would exclude the optimum solution
$\{ac,bd\}$. We deal with this difficulty in two different ways.

\stephead{Which cuts do we need to consider for edge connectivity?}
Call a cut deficient if it has size less than $\lambda$. We first
contract the edges of a Gomory--Hu tree of weight at least
$\lambda$. Every deficient cut respects these contractions.
There are at most $2k$ inclusion-minimal deficient sides in a
feasible instance. They are disjoint and each requires a link
endpoint. We choose a vertex from each of these sides. The
chosen vertices include all the leaves of the contracted tree.
Together with the branching vertices, they divide the tree into
$O(k)$ paths.

On any one path a deficient cut changes sides at most once. We
would like to know the place where this happens. Guessing one
of $n$ places on each of several paths would be too expensive.
Instead we divide the paths into $O(k^2)$ shorter paths called
segments, leaving $O(k^2)$ vertices outside their interiors.
A deficient cut can split at most one segment. Moreover, for
such a cut we know the side of every vertex outside the interior
adjacent to a vertex in the interior.

\stephead{How do we choose the links?}
For each endpoint we guess either the segment interior to
which it belongs or its exact vertex if it lies outside all
interiors. Consider a cut splitting one segment. Number its gaps
from left to right. For a given gap we can count the crossing
edges incident with the interior. To count the other edges and
the chosen links, we minimize over the possible cuts outside
the interior. We obtain a submodular function of the endpoint
occurrences lying to the left of the gap. Moving one occurrence
at a time to the left side changes this minimum by $-1$, $0$ or
$1$. A change of $1$ helps on a suffix of the gaps, and
a change of $-1$ can be accounted for by a prefix after increasing
the demands by one.

There is a difficulty with this description. If we insist that
the positions respect the order we guessed, each link may be
constrained by several other links. We use submodularity to show
that the inequalities obtained from a guessed order are sufficient
even when the final order differs from the guess. For one guess
they hold with the exact cut values of an optimum solution.
We can then describe the interval covers so that each occurrence
of an endpoint is used at most once. Thus the graph of constraints
on the chosen links has maximum degree two. We find an optimum
choice on each path and cycle by dynamic programming.

\stephead{How do we find one link for vertex connectivity?}
We now follow the branching approach of Korhonen and
Thorup~\cite{kt}. Suppose $B$ is the graph after some links have
been chosen and we may add at most $m$ more. We seek a set of
$2^{O(k)}\log(2N)$ links containing a link of a minimum-weight
completion $X$, provided $B$ is still deficient and a completion
exists. We make the weights positive and ensure that different
sets of links have different total weights.

Split each vertex into an input and an output. A separator
vertex can have its input on one side and its output on the
other side. In the network for $B+X$, take a smallest shore $U$
among the cuts of capacity $\lambda$ crossed by a link of $X$.
Let $ab\in X$ be such a link with the output of $a$ in $U$ and
the input of $b$ outside $U$. Using a residual network and a
family of two-colorings, we list sets $S$ of vertices. For one
of these sets, $a\in S$ and the output of every vertex of $S$
belongs to $U$. This is all the information about $U$ that we
need in the algorithm.

\stephead{How much can we spend on the other endpoint?}
Delete $ab$ from $X$ and write $F_0=X\setminus\{ab\}$. In
$B+F_0$, the shores of capacity $\lambda-1$ on the side of $b$
have a least member $W_0$ and a greatest member $O$. An unused
link from an output of $W_0$ to an input outside $O$ completes
$F_0$. Other links may increase the least shore, and under a
suitable condition we can also delete a link and obtain a least
shore contained in the previous one. These operations give a family of sets $F$ used
only in the analysis. We write $W_F$ for the corresponding least
shore.

For a vertex $v$ and $1\le d\le m$, consider a cheapest such
$F$ with $|F|\le m-d$ and the output of $v$ in $W_F$. When
such a set exists, $w(X)-w(F)$ measures how much we can spend on
a link from $v$ to $S$. In particular, $F_0$ is an eligible set
for $b$ when $d=1$. We use a linear program to obtain upper bounds
on slightly perturbed values of these differences and mark a
link if its bound in the first layer exceeds its weight.

\stephead{Why are the layers needed?}
Adding or deleting a link changes the available budget. We
therefore relate the values in consecutive layers. Different
links may require the same input of a separator vertex. We
keep the requests separate and charge for the input only once.

To prove that $ab$ is marked, we suppose that some of the
computed bounds are too small. We increase the coordinates of
maximum shortfall together. One increase can require several
increases in the next layer. We keep one of these dependencies
in a forest and compare the sets of links at its roots to count
the remaining dependencies. This allows us to use a constant
ratio between the coefficients of consecutive layers and to
bound the number of marked links.

\stephead{How do we use the vertex connectivity algorithm for digraphs?}
In the construction of Lando and Nutov~\cite{ln}, each arc $uv$
is represented by an edge from the copy of $u$ in the first
clique to the copy of $v$ in the second. In particular, we can
give the edge representing a link the weight of that link.
This suffices for directed vertex connectivity.

For directed arc connectivity, two arcs leaving the same vertex
may belong to different arc-disjoint paths. Deleting one copy
of their common tail would remove both edges representing them.
We therefore give the arcs leaving a vertex distinct copies of
their tail, and the arcs entering a vertex distinct copies of
their head. We show that a small separator in the resulting graph
gives a directed cut with fewer than $\lambda$ arcs.

\stephead{Organization.}
Section~\ref{sec:setup} gives the common reductions and the
colorings. Sections~\ref{sec:edge}--\ref{sec:edgefinish} prove
Theorem~\ref{thm:edge}. In Section~\ref{sec:vertex} we give the
recursive algorithm for Theorem~\ref{thm:vertex}.
Sections~\ref{sec:structure}--\ref{sec:forest} prove the guarantee
for one branching step, and Section~\ref{sec:end} completes the
running-time analysis. In Section~\ref{sec:directed} we give the
two reductions for digraphs.

\section{Preliminaries}\label{sec:setup}

We first give reductions used in both algorithms. We then describe
the two families of colorings needed in the proofs. All minimum
cut computations in this paper can be performed in polynomial
time using the max-flow min-cut theorem~\cite{ff}.

\subsection{The weights}

We may assume that $k\le |L|$. We multiply all weights by the
product of their positive denominators. This preserves all weight
comparisons and the resulting integers have polynomial bit length.

\begin{lemma}\label{lem:signed}
For either problem, an instance with integer weights can be solved
using at most $2^{k+1}$ instances with nonnegative integer weights
and budgets at most $k$, with polynomial work per instance.
\end{lemma}

\begin{proof}
We consider each possible size $s$ of the solution separately.
For $s=0$ we keep the empty set if $G$ satisfies the requirement.
Fix $1\le s\le k$. Let $D$ consist of the
$s$ cheapest links, breaking ties arbitrarily, and let
$c=\max_{e\in D}w(e)$. For each $J\subseteq D$ we add the links
of $J$ to $G$, keep only the links of $L\setminus D$ available,
and set the remaining budget to $s-|J|$. For an available link
$e$, we set $w'(e)=w(e)-c$. By the choice of $D$, $w'(e)\ge0$.

Suppose the resulting instance has an optimum solution $Y$. Start
with $J\cup Y$ and add any $s-|J|-|Y|$ links of $D\setminus J$.
There are enough such links, and adding them preserves feasibility.
The resulting set has size $s$. Its original weight is at most
\[
 w(J)+w(Y)+(s-|J|-|Y|)c
   = w(J)+(s-|J|)c+w'(Y).
\]
Now let $X$ be a minimum-weight solution of size exactly $s$, if
one exists. Consider the choice $J=X\cap D$. Then $X\setminus J$
is feasible for the resulting instance. Hence $w'(Y)\le
w'(X\setminus J)=w(X\setminus J)-(s-|J|)c$. Substituting this
in the preceding bound gives a solution of weight at most $w(X)$.

Thus, taking the cheapest of the sets constructed for all $s$ and
$J$ gives an optimum solution. If none is constructed there is no
solution. The number of calls is at most $\sum_{s=1}^k 2^s<2^{k+1}$.
\end{proof}

Henceforth the weights are nonnegative integers. Order the links
as $e_0,\ldots,e_{\ell-1}$ and replace the weight of $e_i$ by
$2(2^\ell w(e_i)+2^i)$. The sum of all the terms $2^i$ is less
than $2^\ell$. Hence every strict comparison of original weights
of sets is preserved. Distinct sets now have different weights.
We use $w$ for these new weights. They are positive even integers
of polynomial bit length. Thus, whenever a feasible set exists,
the optimum is unique. Each of its links is necessary, since
removing a dispensable link would strictly decrease the weight.

\subsection{Boundary cases}

In each instance with the new weights we return the empty set
if $G$ already satisfies the requirement. This includes $\lambda=0$
and graphs on at most one vertex under our convention. For edge connectivity, if $n\ge2$
and $\lambda>n-1$, no solution exists since each degree is at most
$n-1$. For vertex connectivity with $\lambda\ge n-1$, the resulting
graph must be complete. Otherwise deleting all vertices except the
endpoints of a missing edge disconnects the graph. Conversely, a
complete graph satisfies the deletion condition. We check whether
all missing edges are available and fit in the budget. Under the
convention that a $\lambda$-vertex-connected graph must have at
least $\lambda+1$ vertices, we first reject instances violating
this size condition. We are left with $\lambda\ge1$ and, for vertex
connectivity, $\lambda\le n-2$.

If the connectivity test fails and either $k=0$ or $L=\emptyset$,
we return \NO. The tests are polynomial by the usual cut
characterization for edge connectivity and Lemma~\ref{lem:cut}
for vertex connectivity. We can reduce $k$ again to the number
of remaining links when necessary. In both algorithms a guess is
implemented by enumerating all the stated choices. Rejecting a
guess means discarding only that choice.

\subsection{Two families of colorings}\label{sec:color}

We use color-coding~\cite{color} in two ways. For edge connectivity
we need distinct colors on a small set whose elements we do not
know. For vertex connectivity we need to prescribe one of two
colors on each element of such a set. We include the constructions
to account for the size of each family separately from the time
taken to list it.

\begin{lemma}\label{lem:hash}
Let $M,s\ge1$. In time polynomial in $M$ and $s$ we can construct
$O(s^2\log(2M))$ colorings of a set of $M$ elements with $4s^2$
colors such that every subset of at most $s$ elements has distinct
colors in some coloring.
\end{lemma}

\begin{proof}
Put $q=4s^2$ and $l=8s^2\lceil\log_2(2M)\rceil$. We first assign
a word of length $l$ over an alphabet of size $q$ to each element.
For each pair of distinct elements $i,j$, let $a_{ij}$ count
the positions at which their words agree. If each letter is
chosen independently and uniformly, the expected value of
$\sum_{i<j}2^{a_{ij}}$ is at most
\[
 M^2(1+1/q)^l \le M^2\exp(l/q)<2^{l/s^2}.
\]
For the last inequality use $2\ln M\le (l/(4s^2))\ln 2$ and
$l/q=l/(4s^2)$. Fix the letters one by one, always choosing a
letter which does not increase the conditional expectation. For
each pair the contribution is $2$ to the power of the number of
already determined agreements times $(1+1/q)$ to the power of
the number of positions still undetermined for this pair.
Thus all comparisons can be made exactly in polynomial time in
$M,s$ and $l$.

In the resulting assignment each pair agrees in fewer than
$l/s^2$ positions. Among any at most $s$ elements, fewer than
$l$ positions have an agreement between some pair. Hence some
position gives distinct letters to the prescribed elements.
Using each position as a coloring proves the lemma.
\end{proof}

\begin{lemma}\label{lem:color}
Let $M\ge1$ and $s\ge1$. In time $2^{O(s^2)}M^{O(1)}$ we can
construct $2^{O(s)}\log(2M)$ red-blue colorings of a set of $M$
elements such that every prescription of colors on at most $s$
elements is extended by some coloring.
\end{lemma}

\begin{proof}
Take the colorings of Lemma~\ref{lem:hash} and write $q=4s^2$ for
the alphabet size and $l$ for the number of colorings.
It remains to color the alphabet. List the prescriptions on at
most $s$ letters. Among all $2^q$ colorings, one covers at least
a $2^{-s}$ fraction of any remaining list, by averaging. Choose
a coloring covering the most remaining prescriptions and repeat.
If the initial list has length $b\le\sum_{i=0}^s\binom qi2^i$,
then after $j$ choices at most $b(1-2^{-s})^j\le b\exp(-j/2^s)$
prescriptions remain. Taking $j>2^s\ln b$ suffices. This uses
$2^{O(s)}$ choices, each found in time $2^{O(s^2)}$ by enumeration.
For a prescription on the original set, one of the $l$ colorings
is injective on its domain. Composing this coloring with a
chosen coloring of the alphabet gives the prescribed colors.
Taking all compositions proves both bounds.
\end{proof}

\section{The edge connectivity problem}\label{sec:edge}

We now turn to the proof of Theorem~\ref{thm:edge}. We are given
$G,L,w,k$ and $\lambda$. We want to add at most $k$ links of
minimum total weight so that every nontrivial cut has size at
least $\lambda$. We apply the reductions in
Section~\ref{sec:setup}. In particular, the weights are positive,
$k\ge 1$ and $G$ has a cut of size less than $\lambda$.

We first contract some sets of vertices that no deficient cut
can separate. We then partition the vertices of the resulting
graph into $O(k^2)$ sets. A set may be large, but we can order
its vertices so that every deficient cut splits at most one
set, and splits that set into a prefix and a suffix. We prove
a slightly stronger property in Lemma~\ref{lem:segments}.

\subsection{A tree and a small set of vertices}\label{sec:ghtree}

For a graph $H$ and $X\subseteq V(H)$, let $d_H(X)$ denote the
number of edges with exactly one endpoint in $X$. We call a
nonempty proper subset $X$ of $V(H)$ a \emph{shore}. A shore is
\emph{deficient} if $d_H(X)<\lambda$. We count parallel edges
with their multiplicities. For disjoint sets $Y$ and $Z$, we use
$e_H(Y,Z)$ for the number of edges with one endpoint in each set.
The cut function is symmetric and submodular. In particular,
for all $X,Y\subseteq V(H)$,
\begin{align}
 d_H(X)+d_H(Y)&\ge d_H(X\cap Y)+d_H(X\cup Y),\label{eq:esub}\\
 d_H(X)+d_H(Y)&\ge d_H(X\setminus Y)+d_H(Y\setminus X).
 \label{eq:eposi}
\end{align}
The first inequality follows by counting each edge. The second
follows by applying the first to $X$ and $V(H)\setminus Y$.

The size of a cut is the number of crossing edges. The link
weights affect the objective only. If some shore of $G$ has cut
size less than $\lambda-k$, we return \NO, since a link increases the size of a cut by at most
one. Compute a Gomory--Hu tree of $G$~\cite{gh}. We use the
following property. For each tree edge $uv$, the partition obtained
by deleting $uv$ gives a minimum $u,v$-cut of $G$, and the weight
of $uv$ in the tree is the size of this cut. Such a tree can be
computed in polynomial time. For a disconnected graph we may
first add edges of capacity zero to connect its components.

Contract the tree edges of weight at least $\lambda$. Let $J$ be
the resulting tree. In $G$ identify all vertices corresponding
to the same vertex of $J$ and denote the resulting graph by $H$.
Thus $V(H)=V(J)$. Delete loops and retain parallel edges. Map the
links to $H$ in the same way, keeping the identity and weight of
each link whose endpoints remain distinct. We discard links that
become loops. In what follows we continue to use $L$ for the list
of remaining links.

\begin{lemma}\label{lem:contract}
This operation preserves the optimum weight and allows us to
recover an optimum set of original links. Every shore $X$ of $H$
satisfies $d_H(X)\ge\lambda-k$. For each $uv\in E(J)$, the
partition given by $J-uv$ is a minimum $u,v$-cut of $H$ of size
less than $\lambda$.
\end{lemma}

\begin{proof}
A cut of $G$ separating the endpoints of a contracted tree edge
has size at least $\lambda$, by the minimum cut property of the
tree edge. Thus every deficient shore of $G$
is a union of contracted classes. A shore of $H$ lifts to a
shore of $G$ with the same cut size, and precisely the same
surviving links cross the two cuts. This also proves the lower
bound on $d_H(X)$.

Given a solution for $G$, discard the links that become loops.
The remaining links suffice for $H$, and their weight does not
increase. Conversely, take the original links corresponding to a
solution for $H$. They satisfy every cut of $G$ respecting the
classes, and every other cut already has size at least $\lambda$.
This proves the assertion about solutions.

Finally, let $uv$ come from the tree edge $u'v'$ before the
contraction. Every cut separating $u$ and $v$ lifts to a cut
separating $u'$ and $v'$. The cut of the original tree edge
respects the classes and gives the cut of $J-uv$. Hence the
latter cut attains the lower bound given by the former.
\end{proof}

Write $V=V(H)$, $d=d_H$ and $e=e_H$ in the remainder of this
section. A deficient shore existed before the contraction, so
$|V|\ge2$ and $H$ still has a deficient shore. If no link
survives, we return \NO. We next choose a small set $T$ meeting
both sides of every deficient cut.

\begin{lemma}\label{lem:edgeT}
In polynomial time we can either conclude that no solution exists
or find a set $T$ of size at most $2k$ such that every deficient
shore meets $T$. In particular, every leaf of $J$ belongs to $T$.
\end{lemma}

\begin{proof}
Consider the inclusion-minimal deficient shores. They are pairwise
disjoint. Indeed, if two distinct such shores $X,Y$ intersect,
then both $X\setminus Y$ and $Y\setminus X$ are nonempty. Their
cut sizes are at least $\lambda$ by minimality, contradicting
\eqref{eq:eposi}. Each minimal deficient shore must contain an
endpoint of a link of any solution. Hence if there are more than
$2k$ of them, there is no solution.

To find these shores, we use the following test. Given $C\subseteq V$,
we can find a deficient shore contained in $C$, if one exists.
For each $u\in C$ and $v\in V\setminus\{u\}$, find a minimum cut
with $u$ on the first side and $(V\setminus C)\cup\{v\}$ on the
second side. We can do this by identifying the vertices required
to be on the second side. If a deficient shore is contained in $C$, we can take $u$
inside it and $v$ outside it. The corresponding minimum cut has
size at most that of the deficient shore. Conversely, any cut
returned by a successful test has a nonempty first side contained
in $C$ and misses $v$.

Start with $C=V$. Whenever the test returns a shore $X$, apply
the test to $X\setminus\{x\}$ for each $x\in X$. If a test succeeds,
replace $X$ by the smaller shore and repeat. When all these tests
fail, $X$ is minimal. Record $X$, delete it from $C$ and continue.
By disjointness no other minimal shore is lost. The number of
tests is polynomial.

Take one vertex from each recorded shore. Every deficient shore
contains a minimal one, and the complement of a deficient shore
is deficient. Finally, each leaf of $J$ is by itself a deficient
shore by Lemma~\ref{lem:contract}.
\end{proof}

\subsection{How does a deficient cut meet a path of the tree?}
\label{sec:treepaths}

Mark all vertices of $T$ and all vertices of $J$ of degree
different from two. Since every leaf belongs to $T$, there are
$O(k)$ marked vertices. We decompose $J$ into paths between
consecutive marked vertices. Suppressing the unmarked vertices
gives a tree on the marked vertices, so there are $O(k)$ paths.

Fix one such path $x_0,x_1,\ldots,x_r,x_{r+1}$, as in
Figure~\ref{fig:treepath}. Put
$P=\{x_1,\ldots,x_r\}$. Let $A$ be the vertex set of the component
of $J-x_0x_1$ containing $x_0$, and let $B$ be the vertex set of
the component of $J-x_rx_{r+1}$ containing $x_{r+1}$. The sets
$A,P,B$ partition $V$, since all vertices of $P$ have degree two
in $J$. For $0\le i\le r$, put
\[
 L_i=\{x_1,\ldots,x_i\},\qquad R_i=P\setminus L_i,\qquad
 S_i=A\cup L_i .
\]
We refer to the place between $x_i$ and $x_{i+1}$ as \emph{gap}
$i$. By Lemma~\ref{lem:contract}, $S_i$ is a minimum
$x_i,x_{i+1}$-cut shore and $d(S_i)\le\lambda-1$.
A shore $X$ \emph{changes sides} at gap $i$ if it contains exactly
one of $x_i,x_{i+1}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 v/.style={circle,draw=baseblue,fill=white,inner sep=2pt},
 anchorpt/.style={rectangle,draw=baseblue,fill=baseblue!13,inner sep=2.2pt}]
 \fill[baseblue!8,rounded corners=7pt] (-.65,-.57) rectangle (1.08,.57);
 \fill[baseblue!8,rounded corners=7pt] (9.52,-.57) rectangle (11.25,.57);
 \draw[baseblue,thick] (.62,0)--(9.98,0);
 \foreach \x/\t in {1.95/1,4.62/i,5.98/{i+1},8.65/r}
  \node[v] at (\x,0) {$x_{\t}$};
 \node[anchorpt] at (.62,0) {$x_0$};
 \node[anchorpt] at (9.98,0) {$x_{r+1}$};
 \node at (-.22,0) {$A$}; \node at (10.83,0) {$B$};
 \foreach \x in {3.28,7.32} \node[fill=white,inner sep=1pt] at (\x,0) {$\cdots$};
 \draw[added,densely dashed,thick] (5.3,-.72)--(5.3,.72) node[above] {gap $i$};
 \draw[baseblue,thick] (1.63,-.37)--(1.63,-.51)--(4.95,-.51)--(4.95,-.37);
 \node[below] at (3.29,-.51) {$L_i$};
 \draw[baseblue,thick] (5.65,-.37)--(5.65,-.51)--(8.97,-.51)--(8.97,-.37);
 \node[below] at (7.31,-.51) {$R_i$};
\end{tikzpicture}
\caption{A path of $J$ between consecutive marked vertices. The
cut of the tree edge $x_ix_{i+1}$ has sides $A\cup L_i$ and
$R_i\cup B$. Edges of $H$ need not be edges of $J$.}
\label{fig:treepath}
\end{figure}

\begin{lemma}\label{lem:onechange}
A deficient shore changes sides at most once on this path.
\end{lemma}

\begin{proof}
Suppose a deficient shore $X$ changes sides at least twice.
Let $i<j$ be the first two gaps where this happens. By taking its complement if necessary, we may assume
that $X$ contains $x_{i+1},\ldots,x_j$ and contains neither $x_i$
nor $x_{j+1}$. The set $S_i\setminus X$ separates $x_i$ and
$x_{i+1}$. Thus $d(S_i\setminus X)\ge d(S_i)$. Applying
\eqref{eq:eposi} to $X,S_i$ gives $d(X\setminus S_i)\le d(X)$.

Put $Y=X\setminus S_i$. Since $Y\cup S_j$ separates $x_j$ and
$x_{j+1}$, we have $d(Y\cup S_j)\ge d(S_j)$. Applying
\eqref{eq:esub} to $Y,S_j$ gives $d(Y\cap S_j)\le d(Y)<\lambda$.
But $Y\cap S_j=\{x_{i+1},\ldots,x_j\}$ is nonempty and misses $T$,
contrary to Lemma~\ref{lem:edgeT}.
\end{proof}

\subsection{Dividing the paths into segments}\label{sec:segments}

A deficient shore may change sides on several of the paths.
Also, even if we know where it changes sides on one path, we do
not yet know which vertices of $A$ and $B$ belong to it. We now
divide the paths further to deal with both difficulties.

We consider only the internal gaps $1\le i<r$. If $r\le1$ there
is nothing to do. For every internal gap put
\[
 u_i=2e(A,V\setminus S_i),\qquad v_i=2e(B,S_i).
\]
The sequence $u_i$ is nonincreasing and the sequence $v_i$ is
nondecreasing. Since $L_i$ and $R_i$ are nonempty and miss $T$,
we have $d(L_i),d(R_i)\ge\lambda$. Using $A=S_0$ and
$B=V\setminus S_r$, we obtain
\begin{align*}
 u_i &= d(A)+d(S_i)-d(L_i)\le\lambda-2,\\
 v_i &= d(B)+d(S_i)-d(R_i)\le\lambda-2 .
\end{align*}
Set $\tau=\lambda-2k+1$. We record the value of $u_i$ if
$u_i\ge\tau$, and the symbol $*$ otherwise. Write $\widehat u_i$
for the record. Define $\widehat v_i$ in the same manner.

\begin{lemma}\label{lem:forced}
Let $X$ be a deficient shore containing $x_i$ and missing $x_{i+1}$.
If $\widehat u_i=*$, then $A\subseteq X$. If $\widehat v_i=*$,
then $B\cap X=\emptyset$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:onechange}, $X$ contains $x_0,\ldots,x_i$ and
misses $x_{i+1},\ldots,x_{r+1}$. Suppose $Y=A\setminus X$ is
nonempty. Since $X\cup S_i$ separates $x_i$ and $x_{i+1}$, its
cut size is at least $d(S_i)$. Hence by~\eqref{eq:esub},
$d(S_i\setminus Y)=d(S_i\cap X)\le d(X)\le\lambda-1$. Thus
\begin{align*}
 u_i &\ge 2e(Y,V\setminus S_i)\\
     &=d(S_i)+d(Y)-d(S_i\setminus Y)\\
     &\ge 2(\lambda-k)-(\lambda-1)=\tau ,
\end{align*}
where the last inequality follows from Lemma~\ref{lem:contract}.
This proves the first assertion. Applying the same argument to
$V\setminus X$ with the path in reverse order proves the second.
\end{proof}

Partition the internal gaps into maximal intervals of consecutive
indices with the same pair $(\widehat u_i,\widehat v_i)$. We call
each such interval a \emph{run}. Each record has at most $2k$
possible values, including $*$, by the upper bound $\lambda-2$.
By monotonicity, there are $O(k)$ runs on the path.

Consider a run and two indices $i<j$ in it. If the first record
is numerical, then $u_i=u_j$. Consequently there is no edge of
$H$ from $A$ to $\{x_{i+1},\ldots,x_j\}$. Similarly, if the
second record is numerical, there is no edge from $B$ to this
set. Thus for either end of the path we know the side of that
entire end whenever its edges to the middle of the run have to
be counted.

For each gap $i$ in the run, let $E_i$ consist of the following
edges of $H$.
\begin{itemize}
\item Include the edges between $L_i$ and $R_i$.
\item If $\widehat u_i=*$, include the edges between $A$ and $R_i$.
\item If $\widehat v_i=*$, include the edges between $B$ and $L_i$.
\end{itemize}
Every deficient cut changing sides at $i$ crosses all edges in
$E_i$, by Lemmas~\ref{lem:onechange} and~\ref{lem:forced}.

\begin{lemma}\label{lem:light}
In each run there is at most one index $i$ with $|E_i|<\lambda/2$.
\end{lemma}

\begin{proof}
For $i<j$ in the run put $Z=\{x_{i+1},\ldots,x_j\}$. Since
$Z$ is nonempty and misses $T$, $d(Z)\ge\lambda$. An edge from
$Z$ to $L_i$ belongs to $E_i$, and an edge from $Z$ to $R_j$
belongs to $E_j$. If an edge goes from $Z$ to $A$, the first
record must be $*$, so the edge belongs to $E_i$. Likewise
every edge from $Z$ to $B$ belongs to $E_j$. We obtain
$\lambda\le d(Z)\le |E_i|+|E_j|$, as required.
\end{proof}

From each run delete the gap of Lemma~\ref{lem:light}, if it
exists. Take the maximal nonempty blocks of consecutive gaps
left in the run. For each such block $[a,b]$ with $a<b$, form
the \emph{segment} $Q=(x_a,\ldots,x_{b+1})$. Its \emph{interior}
is $I_Q=\{x_{a+1},\ldots,x_b\}$. Define
\begin{equation}\label{eq:sides}
 D_Q^L=L_a\cup
 \begin{cases}A&\text{if }\widehat u_a=*,\\
 \emptyset&\text{otherwise,}\end{cases}
 \qquad
 D_Q^R=R_b\cup
 \begin{cases}B&\text{if }\widehat v_a=*,\\
 \emptyset&\text{otherwise.}\end{cases}
\end{equation}
We regard a segment also as the set of its vertices. A cut
\emph{splits} $Q$ if both sides contain vertices of $Q$. This
definition includes the two endpoints of $Q$.

\begin{lemma}\label{lem:segments}
The construction takes polynomial time and has the following
properties.
\begin{enumerate}
\item There are $O(k^2)$ segments and $O(k^2)$ vertices outside
all interiors. No vertex in the interior of one segment belongs
to another segment.
\item The sets $D_Q^L$ and $D_Q^R$ are disjoint and avoid $I_Q$.
They contain the first and the last vertex of $Q$, respectively.
Every neighbor in $H$ of $I_Q$ outside $I_Q$ belongs to their union.
\item Every deficient cut splits at most one segment. If it splits
$Q$, the side containing the first vertex of $Q$ contains a
nonempty proper prefix of $Q$ and no other vertex of $Q$. It
contains $D_Q^L$ and is disjoint from $D_Q^R$.
\end{enumerate}
\end{lemma}

\begin{proof}
On each path there are $O(k)$ runs, and each gives at most two
blocks. Distinct blocks have disjoint gap sets. Two segments on
one path can share only an endpoint, and they contain no marked
vertex. For $r\ge 1$, write $z$ for the number of deleted gaps
and $h$ for the number of blocks, counting also blocks of size
one. The blocks contain $r-1-z$ gaps in total. A block with
$\ell$ gaps contributes $\ell-1$ interior vertices, also for
$\ell=1$. Hence the number of vertices of $P$ outside the
interiors is $1+z+h=O(k)$. Summing over the $O(k)$ paths and
including the marked vertices gives the first assertion.

For the second assertion, the only possible neighbors of $I_Q$
outside $I_Q$ lie in $L_a,R_b,A$ or $B$. If the first record
is numerical there is no edge from $I_Q$ to $A$ since $u_a=u_b$.
The same holds for $B$ and the second record. The remaining
claims follow from~\eqref{eq:sides}.

If a deficient cut splits $Q$, it changes sides at some gap
$i\in[a,b]$. The assertion about the two sides follows from
Lemmas~\ref{lem:onechange} and~\ref{lem:forced}. By
Lemma~\ref{lem:onechange}, it cannot split two segments of the
same path.

Suppose that it splits segments on two different paths, changing
sides at gaps $i$ and $j$ of the respective paths. Denote the
two sets of counted edges by $E_i$ and $E'_j$. Each edge of $E_i$
has an endpoint in $P$, and each edge of $E'_j$ has an endpoint
in the interior of the other path between marked vertices. These
two path interiors are disjoint. If an edge belonged to both
sets, it would have to go from $P$ to the other path interior.
The latter lies entirely in $A$ or entirely in $B$, since no
internal vertex of our path has a branch in $J$. For the edge
to belong to $E_i$, the corresponding record must be $*$. By
Lemma~\ref{lem:forced}, this puts the entire other segment on
one side of the cut, a contradiction. Thus the two sets of edges
are disjoint. The cut has size at least
$|E_i|+|E'_j|\ge\lambda$, again a contradiction.
All steps use only tree operations and edge counts after the
minimum cut computations.
\end{proof}

\section{From cuts to intervals}\label{sec:intervals}

We continue with the proof of Theorem~\ref{thm:edge}. Recall that
$H$ is the contracted graph and $V=V(H)$. Our next
goal is to specify a small amount of information about the links
of a solution. After guessing this information, we will still
have to choose the links. The choices for the two endpoints of
a link are related, since the link must belong to $L$ and the
weight depends on both endpoints.

\subsection{The types of the endpoints}\label{sec:types}

Give a common \emph{type} to the vertices in the interior $I_Q$
of each segment $Q$, using a different type for each segment.
Give each vertex outside these interiors a type of its own.
There are $O(k^2)$ types by Lemma~\ref{lem:segments}. Fix an order
of the two endpoints of every link. We keep this order throughout
the algorithm. We regard a type as the set of vertices assigned
to it.

Guess the number $s\in\{1,\ldots,k\}$ of links to be added.
We have $s$ variables $z_1,\ldots,z_s$, one for each link to
be chosen. Apply Lemma~\ref{lem:hash} to $L$ with parameter $k$
and try each coloring. Guess a distinct color for each variable
and an ordered pair of types for its two endpoints. The domain
$\mathcal L_j$ of $z_j$ consists of the links of the guessed
color with the guessed ordered types. Reject this guess if any
domain is empty. The domains are disjoint, so every choice takes
$s$ distinct links. For any set of $s$ links there is a coloring
and a guess that allow us to choose precisely this set.

If a cut splits no segment, the side of an endpoint depends only
on its type. Thus we can test all these cuts before choosing the
links. Add one arbitrary link from each domain and identify all
the vertices of each segment, including its endpoints. If two
segments meet, the identifications are made transitively. Every
cut of the resulting graph corresponds to a cut splitting no
segment, and conversely, with the same size. Reject the guess if
a minimum cut has size less than $\lambda$. If there is only
one vertex after the identifications, there is no cut to test.
This test does not depend on the chosen representatives.

\subsection{Cuts splitting one segment}\label{sec:local}

Fix a segment $Q$ and write it as $q_0,\ldots,q_g$ in its path
order. From now on we number its gaps locally, from $0$ to $g-1$.
Write $I=I_Q$ and $V_0=V\setminus I$. Let $\mathcal Y$ be the
family of subsets $Y$ of $V_0$ such that
\begin{enumerate}
\item $D_Q^L\subseteq Y$ and $D_Q^R\cap Y=\emptyset$, and
\item for every other segment $Q'$, either $Q'\subseteq Y$ or
$Q'\cap Y=\emptyset$.
\end{enumerate}
In particular $q_0\in Y$ and $q_g\notin Y$. Every other segment
lies in $V_0$ by Lemma~\ref{lem:segments}. The family is closed
under intersection and union. It is nonempty, since the tree cut
at any gap of $Q$ is deficient, and restricting its side containing
$q_0$ to $V_0$ gives a member of $\mathcal Y$.

Put $I_i=\{q_1,\ldots,q_i\}$ for $0\le i<g$, where $I_0=\emptyset$.
We consider the shores $Y\cup I_i$ for $Y\in\mathcal Y$. For
each $i$, let $b_i$ be the number of edges of $H$ with at least
one endpoint in $I$ crossing such a shore. This number is independent
of $Y$. Indeed, any neighbor of $I$ outside $I$ belongs to
$D_Q^L\cup D_Q^R$ by Lemma~\ref{lem:segments}. We can compute $b_i$
by counting these edges for the set $D_Q^L\cup I_i$. Every other
edge of $H$ has both endpoints in $V_0$.

An \emph{occurrence} is a pair $(j,h)$, where $1\le j\le s$ and
$h\in\{1,2\}$. It denotes the $h$-th endpoint of the link chosen
for $z_j$. Let $D$ be the set of occurrences whose guessed type
is $I$. For an actual choice of links and $\alpha\in D$, let
$p_\alpha\in\{1,\ldots,g-1\}$ be the position of this endpoint
in $Q$. Two occurrences may have the same position. We keep
them distinct, even when they refer to the same vertex. This also
applies if both occurrences of a single variable have type $I$.

We define a function $f$ on subsets of $D$ without choosing the
links. For $Y\in\mathcal Y$ and $Z\subseteq D$ assign a bit to
each of the $2s$ occurrences as follows.
\begin{itemize}
\item An occurrence in $D$ has bit one if and only if it belongs
to $Z$.
\item An occurrence outside $D$ has bit one if and only if its
type is contained in $Y$. This is well defined by the choice of
$\mathcal Y$.
\end{itemize}
Let $c(Y,Z)$ be the number of indices $j$ for which the two bits
of $z_j$ differ. Put
\begin{equation}\label{eq:outside}
 f(Z)=\min_{Y\in\mathcal Y}\bigl(d_{H[V_0]}(Y)+c(Y,Z)\bigr).
\end{equation}
We use the subscript $Q$ on any of these objects when considering
several segments at a time. In particular, $D_Q$ denotes the set
of occurrences in the interior, whereas $D_Q^L,D_Q^R$ are sets of
vertices outside it.

\begin{lemma}\label{lem:outside}
We can evaluate $f(Z)$ in polynomial time. The function $f$ is
integer valued and submodular. For $\alpha\notin Z$,
$f(Z\cup\{\alpha\})-f(Z)\in\{-1,0,1\}$.
\end{lemma}

\begin{proof}
Start with $H[V_0]$. Introduce one new vertex for each occurrence
in $D$. Represent each occurrence outside $D$ by one fixed vertex
of its type. For every $j$ add a unit edge joining the two
representatives of its occurrences, using the new vertices for
occurrences in $D$. Ignore loops and keep parallel edges. Denote
this graph by $K$. Identifying the new vertices with their labels,
we have
\[
 d_K(Y\cup Z)=d_{H[V_0]}(Y)+c(Y,Z)
 \qquad\text{for every }Y\in\mathcal Y,\ Z\subseteq D .
\]
To compute $f(Z)$, identify all vertices of every other segment,
force $D_Q^L\cup Z$ onto one side and $D_Q^R\cup(D\setminus Z)$
onto the other side, and find a minimum cut between the two sides.
The identifications are consistent since $\mathcal Y$ is nonempty.

For $Z_1,Z_2\subseteq D$, let $Y_1,Y_2$ attain the two minima.
By submodularity of $d_K$,
\begin{align*}
 f(Z_1)+f(Z_2)
 &\ge d_K((Y_1\cap Y_2)\cup(Z_1\cap Z_2))\\
 &\qquad +d_K((Y_1\cup Y_2)\cup(Z_1\cup Z_2))\\
 &\ge f(Z_1\cap Z_2)+f(Z_1\cup Z_2).
\end{align*}
The second inequality uses closure of $\mathcal Y$ under the two
operations. Changing the bit of one occurrence in $D$ changes
the cost for any fixed $Y$ by at most one, since the corresponding
vertex is incident with only one added edge. Evaluating at the
two minimizers in turn gives the same bound for the two minima.
All cut sizes are integers.
\end{proof}

For a choice of links put $Z_i=\{\alpha\in D:p_\alpha\le i\}$.
The distinction between occurrences and vertices matters in
\eqref{eq:outside}. For an arbitrary $Z$ the assigned bits need
not arise from a cut of the chosen links. For $Z_i$ they always do.

\begin{lemma}\label{lem:local}
Suppose that the test for cuts splitting no segment succeeds.
A choice of one link from every domain is feasible if and only
if, for every segment $Q$ and every gap $i$ of $Q$,
\begin{equation}\label{eq:local}
 b_i+f(Z_i)\ge\lambda .
\end{equation}
\end{lemma}

\begin{proof}
Fix the links. For every $Y\in\mathcal Y$, the cut of $Y\cup I_i$
after adding the links has size exactly
$b_i+d_{H[V_0]}(Y)+c(Y,Z_i)$. The first two terms count disjoint
sets of edges of $H$, and the last term counts the chosen links
crossing the cut. This is a proper cut since it separates $q_0$
and $q_g$. Taking the minimum over $Y$ proves necessity.

Conversely, suppose a cut still has size less than $\lambda$.
It was deficient in $H$. Since the first test succeeded, by
Lemma~\ref{lem:segments} it splits exactly one segment $Q$.
Its side containing $q_0$ has the form $Y\cup I_i$ for some
$Y\in\mathcal Y$ and some gap $i$. Its size is at least
$b_i+f(Z_i)$, contradicting~\eqref{eq:local}.
\end{proof}

\subsection{Guessing an order without imposing it}\label{sec:order}

We want to replace~\eqref{eq:local} by conditions involving at
most two occurrences at a time. We use the greedy construction
for submodular functions~\cite{edmonds,fujishige}. Guess a permutation
$\alpha_1,\ldots,\alpha_t$ of $D$, where $t=|D|$. Set $P_0=\emptyset$,
$P_j=\{\alpha_1,\ldots,\alpha_j\}$ and
$\sigma_{\alpha_j}=f(P_j)-f(P_{j-1})$. These numbers belong to
$\{-1,0,1\}$ by Lemma~\ref{lem:outside}.

\begin{lemma}\label{lem:ordermarg}
For every $Z\subseteq D$ we have
$f(Z)\ge f(\emptyset)+\sum_{\alpha\in Z}\sigma_\alpha$.
Equality holds for every prefix of the permutation.
\end{lemma}

\begin{proof}
Add the elements of $Z$ in the order of the permutation. When
$\alpha_j\in Z$ is added, the current set is $Z\cap P_{j-1}$,
a subset of $P_{j-1}$. By submodularity the increase in $f$ is
at least $f(P_j)-f(P_{j-1})$. Summing these inequalities gives
the bound. For a prefix, the sum telescopes to equality.
\end{proof}

For the current permutation we require
\begin{equation}\label{eq:loweredge}
 b_i+f(\emptyset)+\sum_{\alpha:\ p_\alpha\le i}\sigma_\alpha
 \ \ge\ \lambda
 \qquad (0\le i<g).
\end{equation}
This condition suffices by Lemma~\ref{lem:ordermarg}, irrespective
of the actual order of the positions we choose later. On the other
hand, for any feasible choice of links, consider the permutation
in nondecreasing order of the positions, breaking ties arbitrarily.
For every gap $i$, the set $Z_i$ is a prefix of this same
permutation. Thus~\eqref{eq:loweredge} holds for this guess by
Lemma~\ref{lem:local}. This is why we need no inequalities forcing
successive occurrences of the guessed permutation to be in order.

Let $n_-$ be the number of occurrences with $\sigma_\alpha=-1$.
An occurrence $\alpha$ with nonzero $\sigma_\alpha$ gives one
\emph{variable interval} of gaps, labeled by $\alpha$.
\[
 \begin{array}{c|c|c}
 \sigma_\alpha&\text{interval}&\text{kind}\\ \hline
 -1&[0,p_\alpha-1]&\text{prefix}\\
  1&[p_\alpha,g-1]&\text{suffix}
 \end{array}
\]
All intervals here and below are intervals of integers including
both endpoints. An occurrence with sign zero gives no interval.
Since $-\mathbf 1[p_\alpha\le i]=\mathbf 1[i<p_\alpha]-1$,
condition~\eqref{eq:loweredge} is equivalent to covering each
gap $i$ by at least
\begin{equation}\label{eq:residual}
 r_i=\max\{0,\lambda-b_i-f(\emptyset)+n_-\}
\end{equation}
variable intervals. In particular, we subtract the contribution
of \emph{all} negative signs before asking for a cover, including
those whose prefix intervals may turn out to be unnecessary.

\subsection{Short descriptions of covers}\label{sec:cover}

Put $h=\max_i r_i$. If $h$ exceeds the number of variable
intervals, reject the permutation. If $h=0$ this segment imposes
no further conditions. Suppose $h\ge1$. For each
$\ell\in\{1,\ldots,h\}$ add one \emph{fixed interval} for each
maximal interval of gaps on which $h-r_i\ge\ell$. Give each
interval its own label, including the segment and the level
$\ell$. Intervals from different levels with the same two ends
are distinct. The number of fixed intervals covering $i$ is exactly
$h-r_i$. Thus our requirement is now to cover every gap at
least $h$ times using the variable and fixed intervals together.
No fixed interval contains a gap $i$ with $r_i=h$. Figure~\ref{fig:interval}
gives an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.55cm,every node/.style={font=\small},
 fixed/.style={baseblue,line width=1.8pt},
 varied/.style={added,line width=1.8pt,densely dashed}]
 \foreach \i/\d in {0/2,1/1,2/0,3/1,4/2,5/1,6/1}{
   \node at (\i,0) {$\i$}; \node at (\i,-1) {$\d$};
   \draw[black!17] (\i,-1.46)--(\i,-5.85);
 }
 \node[left] at (-.59,0) {gap $i$};
 \node[left] at (-.59,-1) {demand $r_i$};
 \node[left] at (-.59,-2) {fixed intervals at level $1$};
 \node[left] at (-.59,-3) {fixed interval at level $2$};
 \node[left] at (-.59,-4.35) {first cover};
 \node[left] at (-.59,-5.35) {second cover};
 \draw[fixed] (.72,-2)--(3.28,-2) (4.72,-2)--(6.28,-2) (1.72,-3)--(2.28,-3);
 \draw[black!32] (-.34,-3.68)--(6.34,-3.68);
 \draw[fixed] (.72,-4.35)--(3.28,-4.35) (1.72,-5.35)--(2.28,-5.35);
 \draw[varied] (-.28,-4.35)--(.28,-4.35) (3.72,-4.35)--(6.28,-4.35)
               (-.28,-5.35)--(1.28,-5.35) (2.72,-5.35)--(6.28,-5.35);
\end{tikzpicture}
\caption{Two covers for $h=2$. Solid intervals are fixed and
dashed intervals come from endpoint occurrences. We use $[1,3]$
in the first cover and $[2,2]$ in the second. The fixed interval
$[5,6]$ is unnecessary.}\label{fig:interval}
\end{figure}

\begin{lemma}\label{lem:certificate}
Fix the positions of the occurrences. The demands in
\eqref{eq:residual} are met if and only if there exist $h$ covers
of all the gaps with no interval label used twice. Each cover can
be required to use at most one prefix, at most one suffix and at
most one fixed interval.
\end{lemma}

\begin{proof}
If we have $h$ such covers, then every gap is covered at least
$h$ times. At most $h-r_i$ of the intervals covering $i$ are
fixed, proving the required lower bound for the variable intervals.

Conversely, suppose that the demands are met. We first construct
$h$ covers using distinct labels. Start $h$ empty families. The
first uncovered gap of a family is initially zero, and is $g$
once it covers all gaps. Choose a family whose first uncovered
gap $i$ is smallest. If $i=g$ we are done. Otherwise add to it an
unused interval containing $i$.

We show that such an interval is always available. The successive
values of the smallest first uncovered gap do not decrease.
Each of the other families has used at most one interval
containing $i$. Indeed, as soon as one of its intervals covered
$i$ at an earlier step, the family covered all gaps through $i$,
since that interval also covered its then first uncovered gap,
which was at most $i$. That family could only be chosen again
when the smallest first uncovered gap exceeded $i$. The family
we have just chosen has used no interval containing $i$. At
least $h$ intervals cover $i$, so one remains unused. Each step
advances the first uncovered gap of the chosen family. This proves
that the process terminates with $h$ covers.

In each family discard intervals until the cover is
inclusion-minimal. All prefixes are nested, and so are all
suffixes. Hence at most one of each remains. Two intersecting
fixed intervals are nested, since we took maximal intervals in
nested sets of gaps. Moreover, two disjoint fixed intervals
cannot be adjacent. Otherwise their union would satisfy the
condition of the smaller level, contradicting maximality at
that level. If at least two fixed intervals remain, take two
consecutive ones from left to right. A gap strictly between them
must be covered by a prefix or a suffix. A prefix covering it
contains the entire first interval, and a suffix covering it
contains the entire second interval. Either possibility
contradicts minimality. This proves the assertion.
\end{proof}

\section{Choosing the links of minimum weight}\label{sec:edgefinish}

It remains to show how to use Lemma~\ref{lem:certificate} without
enumerating the positions of the endpoints. There can also be
many fixed intervals, even when the number of links is small.
We explain how to avoid guessing the two ends of such an interval.

\subsection{Conditions involving at most two occurrences}

For each segment $Q$, let $h_Q$ be the value of $h$ obtained in
Section~\ref{sec:cover}. Every occurrence belongs to at most one
set $D_Q$. After the rejection tests we therefore have
\begin{equation}\label{eq:totalcovers}
 \sum_Q h_Q \le \sum_Q |D_Q| \le 2s \le 2k .
\end{equation}
Make one list of all the labeled fixed intervals over all
segments for the current guesses. Its length is polynomial in
the input size, since segment $Q$ contributes at most $h_Q g$
intervals, where $g$ is its number of gaps. Apply
Lemma~\ref{lem:hash} to this list with parameter $2k$ and try
each coloring. If the list is empty we simply omit this step
and allow no fixed interval in a cover.

Consider one segment with $g$ gaps. A single variable interval
cannot cover all the gaps, since every occurrence lies strictly
between $q_0$ and $q_g$. A fixed interval misses a gap of maximum
demand. By Lemma~\ref{lem:certificate}, we need only the four
forms in Table~\ref{tab:covers}. In the table, $P$ denotes the
prefix $[0,p_\alpha-1]$, $S$ denotes the suffix $[p_\gamma,g-1]$
and $F$ denotes a fixed interval $[l,r]$.

\begin{table}[ht]
\centering
\caption{Sufficient conditions for one cover. For an
inclusion-minimal cover of the specified form the conditions are
also necessary.}\label{tab:covers}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\hline
Intervals used & Conditions \\ \hline
$P,S$   & $p_\gamma\le p_\alpha$\\
$P,F$   & $l\le p_\alpha$ and $r=g-1$\\
$F,S$   & $l=0$ and $p_\gamma\le r+1$\\
$P,F,S$ & $l\le p_\alpha$ and $p_\gamma\le r+1$\\ \hline
\end{tabular}
\end{table}

For the first three rows the conditions follow by inspecting the
first and last gaps and checking that no gap is left between the
two intervals. In the last row, if $p_\gamma\le p_\alpha$, then
$P,S$ alone suffice. Otherwise the uncovered gaps of $P,S$ are
precisely $[p_\alpha,p_\gamma-1]$. The conditions require the
same fixed interval to cover this whole interval.

Guess a row for each of the $h_Q$ covers of every segment. Guess
the occurrence of each prefix and suffix in the row, respecting
the segment and the sign. Use no occurrence twice. For every
entry $F$ guess a color of a fixed interval. Use distinct such
colors over all covers and all segments. For a row using $F$,
the condition we impose is that \emph{there exists} a fixed
interval of the current segment and the guessed color satisfying
all the conditions in that row. We can check this by scanning
the list for the segment once the one or two positions are known.
Different rows using fixed intervals can be checked independently,
since their colors differ.

For any assignment of the link variables satisfying the resulting
conditions, we can therefore choose distinct fixed intervals for
all the rows. The rows give the required covers. Conversely, if
the demands are met by some assignment, take the inclusion-minimal
covers in the proof of Lemma~\ref{lem:certificate}. They use at
most $2k$ fixed intervals in total by~\eqref{eq:totalcovers}.
Some coloring is injective on this set of labels. The guess of
their colors, rows and occurrences admits the given assignment.

\subsection{A dynamic program on paths and cycles}\label{sec:edgeDP}

Each row now gives a condition on one or two variables from
$z_1,\ldots,z_s$. If both occurrences belong to the same link
variable, the condition concerns only that variable. For every
condition involving a single variable, delete the links from its
domain that violate this condition. If a domain becomes empty,
reject the guess.

Construct a simple graph $K$ on the indices $1,\ldots,s$. Join
$j$ and $j'$ if a row involves both variables, where $j\ne j'$.
For such a pair let $\mathcal R_{jj'}$ consist of all ordered pairs
of links in $\mathcal L_j\times\mathcal L_{j'}$ satisfying every
row on these variables, in the indicated order. The relation for
the reverse order is its transpose. We compute these relations
by testing all pairs of links. Each row counted at $j$ uses one
of the two occurrences of $z_j$, and no occurrence was used twice.
Consequently the maximum degree of $K$ is at most two. Notice
that we have imposed no additional conditions from the guessed
permutations of Section~\ref{sec:order}.

We give the dynamic program for a component which is a path,
including an isolated vertex. Let $j_1,\ldots,j_t$ be its vertices
in order. For $1\le i\le t$ and $e\in\mathcal L_{j_i}$ let
$A_i(e)$ be the minimum total weight of an assignment to
$z_{j_1},\ldots,z_{j_i}$ satisfying all conditions on these
variables with $z_{j_i}=e$. We use $+\infty$ when no such
assignment exists. Set $A_1(e)=w(e)$. For $2\le i\le t$ set
\[
 A_i(e)=w(e)+
  \min\{A_{i-1}(e'):e'\in\mathcal L_{j_{i-1}},\
     (e',e)\in\mathcal R_{j_{i-1}j_i}\},
\]
where the minimum of the empty set is $+\infty$.

Every feasible assignment ending in $e$ restricts to a feasible
assignment ending in a compatible $e'$. Hence its weight is at
least the right-hand side. Conversely, if the minimum is finite,
take an assignment attaining it for $e'$ and append $e$. The
only edge to an earlier variable is the one to $j_{i-1}$, and
the domains of different variables are disjoint. Thus the new
assignment is feasible and attains the right-hand side. This
proves the recurrence. The optimum for the component is
$\min_e A_t(e)$.

For a cycle, remove the edge $j_tj_1$ and consider every possible
first link $e_1\in\mathcal L_{j_1}$. Initialize $A_1(e_1)=w(e_1)$
and all other entries to $+\infty$. Use the path recurrence and
minimize only over final links $e$ with
$(e,e_1)\in\mathcal R_{j_tj_1}$. Every cycle assignment is
considered when its first link is fixed, and the last test restores
the removed condition. Taking the minimum over the first links
therefore gives the optimum for this cycle.

The components have independent conditions and disjoint domains.
Add their optima and recover the links by storing a minimizing
predecessor at each finite entry. If some component has no
assignment, reject the guess. There are at most $s|L|$ entries
for one path computation, with at most $|L|$ predecessors per
entry. For a cycle we repeat this computation at most $|L|$
times. All these computations take polynomial time.

\subsection{The algorithm and its analysis}\label{sec:edgealgo}

\begin{proof}[Proof of Theorem~\ref{thm:edge}]
Apply Section~\ref{sec:setup} and the construction in
Section~\ref{sec:edge}. For each guess of the number of links,
their colors and their endpoint types, carry out the test for
cuts which split no segment. For every surviving guess, try the
permutations of the occurrences in each segment. Compute the
demands and the fixed intervals. Try the colorings of the fixed
intervals and the descriptions of the covers. In each case run
the dynamic program of Section~\ref{sec:edgeDP}. Return a cheapest
solution found, or \NO\ if none was found.

\stephead{Correctness.}
Consider any assignment returned by the dynamic program. Its
links are distinct and there are at most $k$ of them. By the
conditions in Table~\ref{tab:covers} we have $h_Q$ covers for
each segment $Q$ without reusing an interval. By
Lemma~\ref{lem:certificate} all the demands are met. Thus
\eqref{eq:loweredge} holds. Lemma~\ref{lem:ordermarg} implies
\eqref{eq:local}, even if the positions are in a different order
from the guessed permutation. The test for cuts splitting no
segment has succeeded. Therefore the assignment is feasible by
Lemma~\ref{lem:local}, and Lemma~\ref{lem:contract} allows us to
take the corresponding original links.

Conversely, suppose there is a solution and let $X$ be a
minimum-weight solution after the contraction. Choose $s=|X|$,
a coloring injective on $X$ and the types and colors of these
links. Assign the links of $X$ accordingly. The test for cuts
splitting no segment succeeds. In each segment take the permutation
in nondecreasing order of the positions in this assignment.
By Lemmas~\ref{lem:local} and~\ref{lem:ordermarg}, the demands
are met. Lemma~\ref{lem:certificate} and the second coloring
give guesses of the rows and colors that admit this assignment.
The dynamic program gives a solution of weight at most $w(X)$.
Together with feasibility this proves optimality for the
positive weights. Section~\ref{sec:setup} gives optimality for
the original weights.

\stephead{Running time.}
The decomposition takes polynomial time. Each of the two families
of colorings has polynomial size and can be constructed in
polynomial time by Lemma~\ref{lem:hash}, since $k\le |L|$ before
the reductions. There are $O(k^2)$ colors and $O(k^2)$ types.
Thus the choices for the number of links, their colors and the
ordered pairs of types give $k^{O(k)}$ possibilities for $k\ge2$.
The number of tuples of permutations is at most
$\prod_Q |D_Q|!\le (2k)!$. For fixed permutations we need only
the values of $f$ at the prefixes, which we obtain in polynomial
time by Lemma~\ref{lem:outside}.

By~\eqref{eq:totalcovers}, we have at most $2k$ rows to specify.
For each we choose one of four forms, at most two occurrences
from at most $2k$ occurrences and at most one of $O(k^2)$ colors.
Thus there are $k^{O(k)}$ further guesses. In particular, the
length of the list of fixed intervals does not occur in the
base of this exponential bound. Testing the rows, finding the
relations and running the dynamic program all take polynomial
time for each guess. The reductions of Section~\ref{sec:setup}
make at most $2^{k+1}$ calls with polynomial input length. For
$k\le1$ we may test the empty set and each permitted singleton
directly. This gives the running time $2^{O(k\log k)}N^{O(1)}$.
\end{proof}

\section{The vertex connectivity problem}\label{sec:vertex}

We now prove Theorem~\ref{thm:vertex}. We return to the original
graph $G$ and the set $L$ of missing edges, with weights and
boundary cases handled as in Section~\ref{sec:setup}. In
particular, $1\le\lambda\le n-2$. We wish to make $G$
$\lambda$-vertex-connected by adding at most $k$ links of
minimum total weight.

A separator may contain an endpoint of a link we add. We first
describe a network in which we can count the effect of such
links correctly. We then give the recursive algorithm. The
remaining sections prove the bound on the number of branches
and show that one of them chooses a link of an optimum solution.
The notation for cuts and the other sets in this part of the
paper is independent of Sections~\ref{sec:edge}--\ref{sec:edgefinish}.

\subsection{Cuts and their mates}\label{sec:cuts}

We use $B$ for a graph on $V(G)$, possibly containing some of the
links. For every $v\in V(B)$ we use the notation $v^-$ and $v^+$
for its input and output, respectively. We call them the
\emph{ports} of $v$. Let $\ports$ be the set of all ports. For
$T\subseteq V(B)$, let $\ports(T)$ be the set of ports of $T$.

We use a directed network on the ports. Splitting vertices is
a standard way of testing vertex connectivity by flows~\cite{even}.
We specify the capacities since we also need to study individual
links crossing a cut. For every $v\in V(B)$, the two ports are
distinct. Add a \emph{gate} $v^-v^+$ of capacity one and a reverse
arc $v^+v^-$ of capacity $\lambda+1$. For each $uv\in E(B)$, add
the two arcs $u^+v^-$ and $v^+u^-$ of capacity one.

We call a set $A\subseteq\ports$ a \emph{shore} and write $d_B(A)$
for the capacity of arcs leaving it. We say that $A$ is
\emph{admissible} if it contains an output and misses an input.
It is \emph{normalized} if $v^+\in A$ implies $v^-\in A$. A shore
of capacity at most $\lambda$ is normalized, since otherwise
one of the reverse arcs leaves the shore.

For a set $F$ of links, let $d_F(A)$ count only the arcs of the
links of $F$ leaving $A$. In particular, if the links of $F$ are
missing in $B$, then $d_{B+F}(A)=d_B(A)+d_F(A)$. We say that
the orientation $(u,v)$ of a link $uv$ \emph{crosses} $A$ if
$u^+\in A$ and $v^-\notin A$. At most one orientation of a link
crosses a normalized shore. We always add or delete both arcs of
a link together.

\begin{lemma}\label{lem:cut}
The graph $B$ has the required connectivity if and only if
$d_B(A)\ge\lambda$ for every admissible shore $A$.
\end{lemma}

\begin{proof}
Suppose that deleting a set $M$ of
fewer than $\lambda$ vertices separates two nonempty sets $C$ and
$D$ partitioning $V(B)\setminus M$, with no edge between them.
Take both ports of $C$ and only the inputs of $M$. This is an
admissible shore of capacity $|M|$.

Conversely, suppose $d_B(A)<\lambda$ for an admissible shore $A$.
By normalization, the sets $C=\{u:u^+\in A\}$,
$D=\{v:v^-\notin A\}$ and $M=V(B)\setminus(C\cup D)$ partition
$V(B)$. Both $C$ and $D$ are nonempty. Let $e_B(C,D)$ be the
number of edges joining them. The capacity is $|M|+e_B(C,D)$.
If every pair in $C\times D$ is adjacent, this is at least
$|M|+|C|+|D|-1=n-1$, a contradiction. Choose a nonadjacent pair
$u\in C$, $v\in D$. Delete $M$ and, for each edge between $C$
and $D$, delete one of its endpoints other than $u,v$. This is
possible since $uv$ is missing. We have deleted fewer than
$\lambda$ vertices and separated $u$ and $v$.
\end{proof}

In particular, we can test connectivity by minimum cuts between
an output and an input of a different vertex. Indeed a violating
shore is normalized and separates such a pair. We use the same
test for any smaller threshold in this network. We use the
max-flow min-cut theorem and the integrality of maximum flows
for integral capacities~\cite{ff}.

Let $\bar z$ denote the other port of the vertex of $z$.
The \emph{mate} of a shore $A$ is
$A^*=\{z:\bar z\notin A\}$. Taking mates reverses inclusion and
interchanges unions and intersections. It preserves admissibility
and normalization. For every arc $zz'$ there is an arc
$\overline{z'}\,\bar z$ of the same capacity. Thus $d_B(A)=d_B(A^*)$,
and $(u,v)$ crosses $A$ if and only if $(v,u)$ crosses $A^*$.

We use the following identity. For any shores $A,C$, let
$\eta_B(A,C)$ denote the total capacity of arcs in either direction
between $A\setminus C$ and $C\setminus A$. Counting the contribution
of each arc gives
\begin{equation}\label{eq:uncross}
 d_B(A)+d_B(C)=d_B(A\cap C)+d_B(A\cup C)+\eta_B(A,C).
\end{equation}
This proves submodularity of $d_B$. When we use a lower bound on
the capacities of the intersection and union, we will check that
the intersection contains an output and the union misses an input.

\subsection{The recursive algorithm}\label{sec:algorithm}

In a recursive call $\solve(B,L,m)$, the graph $B$ includes all links
already chosen in the call sequence, $L$ is the set of links still
available and $m$ is the number of links we may still add. The weights
are restricted to $L$. A \emph{completion} is a subset of $L$ of size
at most $m$ whose addition to $B$ gives the required connectivity.
We keep the original budget $k$ in the running-time bounds.

Call an admissible shore \emph{deficient} if its capacity in $B$ is
less than $\lambda$. We will use a set $T\subseteq V(B)$ with the
following property.
\begin{equation}\label{eq:pins}
 |T|\le 2k+2,\qquad
 \text{each deficient shore contains a $T$ output and misses a $T$ input.}
\end{equation}
A $T$ output (input) is an output (input) of a vertex of $T$.
We obtain $T$ by iterative compression~\cite{rsv}. We describe
how to do so before giving the steps of $\solve$.

Order the links and initially add all of them to the base graph
without charging for them. If this graph fails the connectivity
test we return \NO. Otherwise, we start with the empty solution
and transfer the links, one at a time, from the base graph to the
available set. At each step we solve the problem on the current
base graph with the available links and budget $k$. The preceding
solution together with the newly transferred link forms a set
$R$ of at most $k+1$ links which suffices to augment the current
base graph. We take $T$ to be the endpoints of the links in $R$.
Throughout the recursive calls of this step, adding the links of
$R$ that are still missing suffices. Hence every deficient shore
is crossed by a link of $R$, which proves~\eqref{eq:pins}.

If a step fails we may return \NO, since a solution of the original
instance restricted to the transferred links would have sufficed
at this step. In the last step the base graph is $G$ and all links
are available. If the original list is empty, it suffices to test $G$.

\stephead{The steps of $\solve$.}
\begin{enumerate}
\item If $B$ has the required connectivity, return $\emptyset$.
Otherwise, if $m=0$ or $L=\emptyset$, return \NO.
\item Put $\beta=\max\{0,\lambda-m\}$. If an admissible shore
has capacity less than $\beta$, return \NO.
\item Compute the set $\calC$ of links given by
Lemma~\ref{lem:candidate} below.
For each $e\in\calC$, call $\solve(B+\{e\},L\setminus\{e\},m-1)$.
If the call returns a completion, add $e$ to it and keep the
resulting set.
\item If no set was kept, return \NO. Otherwise return a set of
minimum weight among the sets kept.
\end{enumerate}

The test in Step~2 is valid since a shore of capacity below $\beta$
is normalized and each added link increases its capacity by at most
one. For the rest of the paper we work at a call reaching Step~3.

\begin{lemma}\label{lem:candidate}
Given $B,L,m$ and $T$ as above, we can compute a set
$\calC\subseteq L$ of size $2^{O(k)}\log(2N)$ in deterministic time
$2^{O(k^2)}N^{O(1)}$. If there is a completion, then $\calC$
contains a link of the minimum-weight completion.
\end{lemma}

Our main task is to prove Lemma~\ref{lem:candidate}. In
Section~\ref{sec:structure} we choose a link of the optimum
completion for the analysis. Section~\ref{sec:left} describes how
to restrict one of its endpoints. In Section~\ref{sec:lp} we give
the linear program for the other endpoint. Sections~\ref{sec:proof}
and~\ref{sec:forest} prove that the link is marked. We finish the
proof of Theorem~\ref{thm:vertex} in Section~\ref{sec:end}.

\section{Choosing a link of an optimum completion}\label{sec:structure}

Let $X$ be the minimum-weight completion at the current call.
We assume that it exists only for the proof of the guarantee in
Lemma~\ref{lem:candidate}. The procedure for finding the candidates
does not need to know $X$ or to enumerate the auxiliary sets of
links defined in this section. Write
$H^+=B+X$ and $h=\lambda-1$. For a graph $H$, a $j$-shore of
$H$ is an admissible shore of capacity $j$ in $H$.

\subsection{Two families of minimum cuts}

We use the closure of minimum cut shores under intersection and
union for a fixed source and sink~\cite{pq}. For completeness,
we give the short uncrossing argument, since the source and sink
will change in the proof.

For every $e\in X$, the graph $H^+-e$ fails the connectivity
test. A deficient shore of this graph is normalized. Adding $e$
increases its capacity by at most one and makes it at least
$\lambda$. Thus it is an $h$-shore of $H^+-e$ and a
$\lambda$-shore of $H^+$ crossed by $e$. By taking its mate
we get such a shore for the other orientation of $e$.

Among all $\lambda$-shores of $H^+$ crossed by a link of $X$,
choose a shore $U$ with the minimum number of ports. Fix a link
$y=ab\in X$ with $a^+\in U$ and $b^-\notin U$. We will show that
the algorithm marks $y$. Put $F_0=X\setminus\{y\}$,
$H_0=B+F_0$ and $O=U^*$.

\begin{lemma}\label{lem:first}
Every admissible shore of $H_0$ has capacity at least $h$.
Its $h$-shores consist of a family with a least member $W_0$
and a greatest member $O$, and the mates of this family.
Moreover, $b^+\in W_0$.
\end{lemma}

\begin{proof}
Deleting $y$ can create no admissible shore of capacity below $h$,
since adding it back increases the capacity of such a shore by
at most one. Every $h$-shore is crossed by exactly one orientation
of $y$. Consider first those crossed by $(a,b)$. They contain $a^+$
and omit $b^-$. The intersection and union of any two of them are
admissible. By~\eqref{eq:uncross} both have capacity $h$, and both
are crossed by $(a,b)$. Hence this family has a least and a greatest
member under inclusion. Its least member is $U$, since a smaller
one would contradict our choice of $U$ in $H^+$. Taking mates gives
the family crossed by $(b,a)$, with greatest member $O$. Its least
member $W_0$ contains $b^+$.
\end{proof}

We next prove an inequality used when we delete a link. We state
it so that we can apply it with either of the two families in
Lemma~\ref{lem:first}, and later with other sets of links.

Suppose $F\subseteq L$ and $H=B+F$ satisfy the following two
conditions.
\begin{enumerate}
\item Every admissible shore of $H$ has capacity at least $h$.
\item The $h$-shores consist of a family with least member $W$
and greatest member $M$, and the mates of the members of this
family.
\end{enumerate}
We refer to the family with least member $W$ as the selected
family. Its members contain $W$, and all members of the other
family are contained in $W^*$. A normalized admissible shore
contains an output whose corresponding input it also contains.
This output does not belong to its mate. In particular, no member
of the other family can contain $W$. Also, every member of the
other family contains $M^*$, which has an output outside $M$.
It follows that a proper admissible subset of $W$ has capacity
at least $\lambda$ in $H$.

\begin{definition}\label{def:blocked}
An orientation $(u,v)$ of a link of $F$ is \emph{internal to $W$}
if $u^+,v^-\in W$. Such an orientation is \emph{blocked} if there
is a $\lambda$-shore $C$ of $H$ crossed by $(u,v)$ such that
$C\cup W$ contains every input. Otherwise, it is \emph{unblocked}.
\end{definition}

If $(u,v)$ is internal to $W$, every selected shore contains
$u^+,u^-$ and $v^-$. Thus neither orientation of $uv$ crosses
a selected shore, and by taking mates neither crosses any
$h$-shore. Notice that $v^+$ need not belong to $W$.

\subsection{An inequality for blocked orientations}\label{sec:blocked}

Suppose $Z$ is a proper admissible subset of $W$. We already know
that $d_H(Z)\ge\lambda$. We need to use some of this capacity
after removing links of $F$. The next lemma shows that we may
discount every blocked internal orientation leaving $Z$, provided
that we retain the ports of $T$ in $W$.

\begin{lemma}\label{lem:blocked}
Let $H,F,W,M$ satisfy the two conditions above. Let $Z\subsetneq W$
be normalized and admissible with $W\cap\ports(T)\subseteq Z$.
If $b_Z$ blocked internal orientations cross $Z$, then
$d_H(Z)\ge\lambda+b_Z$.
\end{lemma}

\begin{proof}
Put $P=W^*$ and $A=Z^*$. Then $P\subsetneq A$ and
$A\setminus P$ contains no port of $T$. For every orientation
$(u,v)$ counted in $b_Z$, choose one shore $C$ as in
Definition~\ref{def:blocked}. Let $D=C^*$ and associate with it
the arc $v^+u^-$. We keep a separate copy of $D$ for each
orientation that gives rise to it. We have the following properties.
\begin{itemize}
\item $D$ is a $\lambda$-shore. It contains $v^+$ and misses
$u^-$. It has no output in common with $P$, since $C\cup W$
contains all inputs.
\item $v^+\in A\setminus P$ because $v^-\in W\setminus Z$.
Also $u^-\notin A$ because $u^+\in Z$.
\end{itemize}

\stephead{Keeping a common input outside the shores.}
Choose an input $z$ outside $A$ contained in the fewest of the
chosen shores $D$. Such an input exists because $Z$ contains an
output. The output corresponding to $z$ belongs to $Z$. Hence
$z\in W$ by normalization. Keep all the copies of $D$ missing $z$.

For each associated arc, at least one of its two ports belongs to
a kept shore. Indeed, if its own shore is kept, the tail belongs
to that shore. Otherwise its own shore contains $z$ but misses the
head $u^-$. Since $u^-$ is an input outside $A$, it belongs to at
least as many copies as $z$. Thus some copy containing $u^-$
misses $z$.

\stephead{Making the sets disjoint on outputs.}
Whenever two kept shores have an output in common, replace them by
their union. Both their intersection and their union are admissible,
miss $z$, and have no output in common with $P$. Neither can be
a selected $h$-shore, since it would have to contain $W$ and hence
$z$. Neither can belong to the other family, since it would be
contained in $P$ and would have an output there. Thus both have
capacity at least $\lambda$ in $H$. By~\eqref{eq:uncross} both
have capacity exactly $\lambda$. At the end we obtain sets
$D_1,\ldots,D_s$ of capacity $\lambda$, pairwise disjoint on
outputs. Each contains an output of $A\setminus P$, since it
contains the tail associated with one of its original copies.

\stephead{Counting the arcs.}
Set $A_0=A$ and $A_i=A_{i-1}\cup D_i$ for $i\in\{1,\ldots,s\}$.
Let $J_i=A_{i-1}\cap D_i$. Each $J_i$ contains an output and
misses $z$. All its outputs belong to $A\setminus P$, since the
$D_i$ are pairwise disjoint on outputs and have no output in $P$.
In particular $J_i$ has no $T$ output. By~\eqref{eq:pins},
$d_B(J_i)\ge\lambda$. Applying~\eqref{eq:uncross} to
$A_{i-1},D_i$ gives
\begin{align*}
 d_H(A_{i-1})+\lambda
 &=d_H(A_i)+d_H(J_i)+\eta_H(A_{i-1},D_i)\\
 &\ge d_H(A_i)+\lambda+d_F(J_i)+\eta_H(A_{i-1},D_i).
\end{align*}
We claim that the sum of the last two terms over all $i$ is at
least $b_Z$. For an associated arc, take the first $D_i$ containing
either of its ports. If it contains the tail, then the tail
belongs to $J_i$ and the head does not, as the head was outside
$A$ and outside all earlier sets. Thus the arc contributes to
$d_F(J_i)$. This also covers the case in which $D_i$ contains both
ports. If $D_i$ contains only the head, then the tail belongs to
$A_{i-1}\setminus D_i$ and the head belongs to
$D_i\setminus A_{i-1}$. Hence the arc contributes to
$\eta_H(A_{i-1},D_i)$. Distinct associated arcs give distinct
unit contributions.

Finally, $A_s$ strictly contains $P$ and misses $z$. It cannot
be in the other family, whose members are contained in $P$, or
in the selected family, whose members contain $z$. Hence
$d_H(A_s)\ge\lambda$. Summing the inequalities and using the
mate of $Z$ gives $d_H(Z)=d_H(A_0)\ge d_H(A_s)+b_Z\ge\lambda+b_Z$.
\end{proof}

\begin{lemma}\label{lem:strict}
We have $d_B(U)\le h$. For every proper subset $Z$ of $U$ with
$U\cap\ports(T)\subseteq Z$, we have $d_B(Z)>d_B(U)$.
\end{lemma}

\begin{proof}
The first inequality follows since $y$ crosses $U$ in $H^+$.
In particular $U$ contains a $T$ output by~\eqref{eq:pins}.
Thus $Z$ is admissible. If it is not normalized, its capacity is
at least $\lambda+1$. We may therefore assume that it is normalized.

Use Lemma~\ref{lem:first} with the family having least member $U$
as the selected family. We first show that every internal orientation
$(u,v)$ of a link in $F_0$ is blocked in $H_0$ with respect to $U$.
Take a $\lambda$-shore $C$ of $H^+$ crossed by $(u,v)$, which
exists by the necessity of this link. If $C\cup U$ misses an input,
then $C\cap U$ and $C\cup U$ are admissible since $u^+\in C\cap U$.
Both have capacity $\lambda$ in $H^+$ by~\eqref{eq:uncross}.
But $C\cap U$ is crossed by $(u,v)$ and is a proper subset of $U$,
as it misses $v^-$. This contradicts the choice of $U$. Therefore
$C\cup U$ contains all inputs. Deleting $y$ from $H^+$ could only lower the capacity of $C$
to $h$. In that case the internal orientation $(u,v)$ would
cross an $h$-shore of $H_0$, which is impossible. Thus $C$ is a
$\lambda$-shore of $H_0$, proving blockedness.

Every arc of $F_0$ leaving $Z$ either leaves $U$ or is one of the
$b_Z$ orientations in Lemma~\ref{lem:blocked}. Consequently,
\[
 d_B(Z)=d_{H_0}(Z)-d_{F_0}(Z)
 \ge \lambda+b_Z-d_{F_0}(U)-b_Z
 =d_B(U)+1.
\]
This proves the lemma.
\end{proof}

\subsection{Adding and deleting links}\label{sec:moves}

We now return to the selected family with greatest member $O=U^*$.
Let $\calF$ be the family of subsets of $L$ obtained by starting
with $F_0$ and applying the two operations below any finite number
of times. The family need not be computed. For a current $F$, put
$H=B+F$ and let $W_F$ be the least of its $h$-shores contained in
$O$. Write $W=W_F$. We will verify that this is well defined.

\begin{enumerate}
\item \emph{Addition.} If $uv\in L\setminus F$, $u^+\in W$,
$v^-\in O$ and $|F|\le m-2$, we may add $uv$ to $F$.
\item \emph{Deletion.} If $uv\in F$ and $(u,v)$ is internal to $W$
and unblocked in $H$, we may delete $uv$ from $F$.
\end{enumerate}
In both operations we may use either orientation.

\begin{lemma}\label{lem:moves}
For every $F\in\calF$, we have $|F|\le m-1$. The two conditions
preceding Definition~\ref{def:blocked} hold with $H=B+F$,
$W=W_F$ and $M=O$. The links of $F$ crossing $O$ are exactly the
links of $F_0$ crossing $O$. In particular $y\notin F$.
Furthermore, the following statements hold.
\begin{enumerate}
\item After an addition of $uv$ using $(u,v)$, the new least
shore contains $W_F$ and $v^-$.
\item After a deletion of $uv$ using $(u,v)$, the new least
shore is contained in $W_F$ and contains $u^+$.
\item If $uv\in L\setminus F$, $u^+\in W_F$ and $v^-\notin O$,
then $F\cup\{uv\}$ is a completion.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed by induction on the number of operations.
Lemma~\ref{lem:first} gives the initial conditions. Suppose the
conditions hold for $F$. The size bound is immediate from the
two operations.

\stephead{Addition.}
Every selected shore contains $u^+$ and $u^-$. Hence the
orientation $(v,u)$ does not cross it. A selected shore remains
of capacity $h$ precisely when it contains $v^-$. In particular,
$O$ remains of capacity $h$. No new $h$-shore is created. The
surviving selected shores have a common output and miss an input
outside $O$. Repeated intersection and~\eqref{eq:uncross} give
their least member. It contains $W_F$ and $v^-$. The other surviving
shores are their mates, and the link added does not cross $O$.

\stephead{Deletion.}
The link crosses no $h$-shore in either direction. Deleting it
cannot create a shore of capacity below $h$, since such a shore
would be normalized and its capacity could have decreased by at
most one. All old $h$-shores survive. Every new $h$-shore had
capacity $\lambda$ before the deletion. Taking mates if necessary,
let $C$ be such a shore crossed by $(u,v)$. Its intersection with
$W$ contains $u^+$ and misses $v^-$, so it is a proper admissible
subset of $W$. It has capacity at least $\lambda$ in $H$. Since
$(u,v)$ is unblocked, $C\cup W$ misses an input. Thus
\[
 \lambda+h=d_H(C)+d_H(W)
 \ge d_H(C\cap W)+d_H(C\cup W)
 \ge \lambda+h .
\]
It follows that $C\cup W$ is an old $h$-shore. It contains $W$
and hence is selected. In particular $C\subseteq O$.

All the old selected shores and the new shores oriented as $C$
lie in $O$ and contain $u^+$. Their mates contain $O^*=U$ and
therefore have an output outside $O$. It follows by intersection
in the new graph that the selected shores have a least member.
This member is contained in $W$ and contains $u^+$. The deleted
link did not cross $O$, which proves the assertion about the
crossing links in both operations. Since $y$ crosses $O$ and
$y\notin F_0$, no set obtained by the two operations contains $y$.

\stephead{Completion.}
Under the assumptions of the last statement, $uv$ crosses every
selected shore from $u^+$ to $v^-$. Its opposite orientation
crosses every mate. Thus adding it brings all admissible capacities
to at least $\lambda$. Since $|F|+1\le m$, this gives a completion.
\end{proof}

\section{Restricting the first endpoint}\label{sec:left}

Recall that we want to mark $y=ab$, where $a^+\in U$ and
$b^-\notin U$. We will enumerate pairs $(p,S)$, where
$p\in T\cap S$ and $S\subseteq V(B)$. We call a pair \emph{good}
if
\begin{equation}\label{eq:good}
 a\in S\qquad\text{and}\qquad \{v^+:v\in S\}\subseteq U.
\end{equation}
For a good pair, normalization of $U$ implies that neither port
of a vertex in $S$ belongs to $O=U^*$. In particular $p^-\notin O$,
$b\notin S$, and both endpoints of any internal orientation of
$W_F$ are outside $S$. We need only the two conditions
in~\eqref{eq:good}. In particular, we need not reconstruct all
of $U$.

\subsection{Finding a set of outputs}\label{sec:vertexleft}

By Lemma~\ref{lem:strict}, deleting ports from $U$ increases its
capacity if we retain its ports of $T$. We first explain how to
use this property when the capacity is small. The following
lemma is stated for a directed network $K$ with unit arcs, where
parallel arcs are allowed. Write $d_K$ for its outgoing cut
capacity.

We use the red-blue colorings of Lemma~\ref{lem:color}.

\begin{lemma}\label{lem:filter}
Let $A$ be a nonempty set of vertices of $K$ and $m\ge1$. Suppose
an unknown set $U$ contains $A$, has $d_K(U)<m$, and satisfies
$d_K(Z)>d_K(U)$ whenever $A\subseteq Z\subsetneq U$.
For any specified subset of vertices to use as seeds, we can list
$2^{O(m)}\log(2+|E(K)|)$ sets of seeds such that, for each seed
$z\in U$, one listed set contains $z$ and is contained in $U$.
The time is $2^{O(m^2)}(|V(K)|+|E(K)|)^{O(1)}$.
\end{lemma}

\begin{proof}
Reverse all arcs of $K$ to obtain $J$. Apply Lemma~\ref{lem:color}
with $s=2m$ to its arcs. If there are no arcs use the single empty
coloring. For each coloring perform the following search from
each seed $z$. Set the sources to $D=\{z\}$ and the sinks to $A$.
\begin{enumerate}
\item Compute the minimum capacity of a shore containing $D$ and
disjoint from $A$ in $J$. If $D\cap A\ne\emptyset$, take this
minimum to be infinity. If the minimum is at least $m$, accept
the seed and stop.
\item Let $C$ be the largest minimum source shore. If no blue
arc leaves $C$, reject the seed and stop. Otherwise replace $D$
by $C$ together with the heads of all blue arcs leaving $C$,
and go to Step~1.
\end{enumerate}
List the set of accepted seeds for each coloring. The largest
minimum shore exists by closure under union. It can be found
by a maximum flow after identifying sources and identifying sinks.
In the residual network it consists of the vertices which cannot
reach the sink. Indeed no residual arc leaves this set, and every
minimum source shore is closed under residual reachability.
Each execution of Step~2 that continues increases the minimum
strictly, since the new sources strictly contain the largest
previous minimum shore. This proves the time bound.

\stephead{Excluding seeds outside $U$.}
Put $R=V(J)\setminus U$. Then $d_J(R)=d_K(U)<m$. Every strict
superset of $R$ disjoint from $A$ has larger capacity, by taking
complements. Prescribe red on all arcs leaving $R$. Whenever
$D\subseteq R$, the largest minimum shore $C$ is contained in $R$.
Otherwise $C\cap R$ is feasible for $D$ and $C\cup R$ costs
strictly more than $R$, contradicting submodularity. Hence the
search stays inside $R$ and the minimum never reaches $m$.
Thus every seed outside $U$ is rejected.

\stephead{Including a given seed $z\in U$.}
There is a path from $z$ to $A$ in $J[U]$. Otherwise let $P$
consist of the vertices reachable from $z$ in $J[U]$. No arc of
$K$ goes from $U\setminus P$ to $P$. Thus $U\setminus P$ contains
$A$ and has capacity in $K$ at most $d_K(U)$, a contradiction.
Fix such a path. Starting with all arcs red, whenever Step~2 is
reached, color the first arc of the path leaving $C$ blue and
continue. This arc exists because $z\in C$ and $C$ misses $A$.
Its tail belongs to $U$, so it is not prescribed red. The minimum
increases at each step, and at most $m$ blue arcs are needed.

We verify that adding further blue arcs cannot invalidate this
choice. For two nested source sets disjoint from $A$, their largest
minimum shores are nested in the same order. Indeed, intersection
is feasible for the smaller sources, union for the larger ones,
and submodularity and maximality give the assertion. Suppose a
coloring containing all the chosen blue arcs rejects $z$ at a
largest minimum shore $C'$ of capacity less than $m$. For sources
$C'$ the largest minimum shore is again $C'$, since every feasible
superset was feasible for the sources at rejection. By nesting,
as long as the planned search has sources in $C'$, its largest
minimum shore is contained in $C'$. Its new sources also lie in
$C'$, since no blue arc of the rejecting coloring leaves $C'$.
Starting from $z$, the planned search could therefore never
reach value $m$, a contradiction.

The red and blue prescriptions together concern at most $2m$
arcs. One coloring extends them and produces the required set.
\end{proof}

\begin{lemma}\label{lem:vertexleft}
We can list $2^{O(k)}\log(2N)$ pairs
$(p,S)$ in deterministic time $2^{O(k^2)}N^{O(1)}$ so that, if
a completion exists, some listed pair is good.
\end{lemma}

\begin{proof}
Guess $p,q\in T$ and $A\subseteq\ports(T)$ with $p^+\in A$,
$q^-\notin A$ and $p\ne q$. The intended choices are
$A=U\cap\ports(T)$, $p^+\in U$ and $q^-\notin U$. They exist
by~\eqref{eq:pins} and normalization. In the split network of $B$
send an integral flow of value $\beta$ from $p^+$ to $q^-$.
This is possible by the test of Step~2 of $\solve$. Let $K$
be its residual network, expanding capacities into unit arcs.
For every shore $Z$ containing $p^+$ and missing $q^-$ we have
$d_K(Z)=d_B(Z)-\beta$, since the net flow out of $Z$ is $\beta$.

For the intended choices, $d_K(U)\le h-\beta\le m-1$.
Every proper subset of $U$ containing $A$ contains $p^+$
and misses $q^-$, so Lemma~\ref{lem:strict} gives the strict inequality
needed in Lemma~\ref{lem:filter}. Use all outputs as seeds.
For each listed set of outputs let $S$ consist of their vertices.
Keep the pair $(p,S)$ if $p\in S$ and $S\ne V(B)$. The seed $p^+$
is always accepted as it is a sink. Applying Lemma~\ref{lem:filter}
to $a^+$ proves that a good pair is kept. The split network has
polynomially many unit arcs since $\lambda\le n-2$. Finally
$|\ports(T)|\le4k+4$, giving the claimed bounds.
\end{proof}

\section{A linear program for the second endpoint}\label{sec:lp}

We now describe the remaining step of the algorithm in
Lemma~\ref{lem:candidate}. We are given $B,L,m,T$ and a pair
$(p,S)$ from Section~\ref{sec:left}. In this section we do not
assume that the pair is good. In particular, neither $U$ nor $O$
is used to construct the linear program.

\subsection{The variables and the cost of a set}

For a link with exactly one endpoint in $S$, write its endpoint
in $S$ first. Let $\calD$ be the set of such ordered pairs. Let
$\Del$ contain both orientations of every link with both endpoints
outside $S$. A link with both endpoints in $S$ is used in neither
set. Put $T'=T\setminus\{p\}$ and $t=|T'|$.

Our ground set $\Omega$ has one coordinate $v^+$ for every
$v\in V(B)\setminus\{p\}$ and one further coordinate $r_{uv}$ for
each $(u,v)\in\Del$. We call $r_{uv}$ a \emph{request} for the
input $v^-$ from the output $u^+$. The linear program will have
one variable for each coordinate in each of $m$ layers. In
particular, even if $uv$ and $u'v$ have the same second endpoint,
$r_{uv}$ and $r_{u'v}$ are distinct. We will charge only once
for including $v^-$.

For $Q\subseteq\Omega$, let $A(Q)=\{u:u^+\in Q\}$. We define a
function $b$ on nonempty subsets of $\Omega$. Write $A=A(Q)$
and let $N_B(A)$ denote the union
of the neighborhoods of the vertices in $A$. Put
\begin{align}
 I(Q)&=T'\cup A\cup\bigl(N_B(A)\setminus\{p\}\bigr)
           \cup\{v:r_{uv}\in Q\text{ for some }u\},\label{eq:inputs}\\
 Y(Q)&=\{u^+:u\in A\}\cup\{v^-:v\in I(Q)\}.\label{eq:lift}
\end{align}
Define $b(Q)$ by
\begin{equation}\label{eq:base}
 b(Q)=|I(Q)|-|A|+|N_B(p)\cap A|
  +\lambda\bigl|\{(u,v)\in\Del:r_{uv}\in Q,\ u\notin A\}\bigr|.
\end{equation}
For example, if $r_{uv}$ and $r_{u'v}$ belong to $Q$, both require
$v^-$ in $Y(Q)$. If $v\notin A$, their common input contributes
one to $|I(Q)|-|A|$. If $v\in A$, its gate does not leave the shore.
The last term in~\eqref{eq:base} charges separately for each
request whose own output is missing.

\begin{lemma}\label{lem:lift}
For every nonempty $Q\subseteq\Omega$, the set $Y(Q)$
in~\eqref{eq:lift} minimizes $d_B$ over normalized shores having output vertices exactly $A(Q)$, missing $p^-$, and
containing the inputs of $T'$ and all requested inputs of $Q$.
Its capacity is the sum of the first three terms
of~\eqref{eq:base}.
\end{lemma}

\begin{proof}
All required inputs are different from $p^-$. Start with any
shore satisfying the requirements. For each missing input $v^-$
with $v\in N_B(A)\setminus\{p\}$, include it. This adds at most
one outgoing gate and saves at least one outgoing arc from a
vertex of $A$. No output changes. Next, remove every input outside
$I(Q)$. Such an input has neither its own output nor a neighbor's
output in the shore. Hence this removal cannot increase capacity.
We obtain $Y(Q)$. Its outgoing gates number $|I(Q)|-|A|$.
All outgoing arcs corresponding to edges of $B$ go to $p^-$,
and their number is $|N_B(p)\cap A|$ since $B$ is simple.
\end{proof}

Put $g(\emptyset)=0$, and for nonempty $Q$ put
\begin{equation}\label{eq:g}
 g(Q)=b(Q)-\lambda+2m+t .
\end{equation}
We need a submodular function, including on disjoint sets.
We obtain one by allowing a partition of $Q$. Set $f(\emptyset)=0$
and for nonempty $Q$ define
\begin{equation}\label{eq:partition}
 f(Q)=\min_{\pi}\sum_{P\in\pi}g(P),
\end{equation}
where $\pi$ ranges over all partitions of $Q$ into nonempty sets.
This operation is also known as Dilworth truncation~\cite{fujishige}.
We include the proof of the properties we need.

\begin{lemma}\label{lem:submod}
For every nonempty $Q\subseteq\Omega$, $g(Q)\ge m+t$.
The function $f$ is nonnegative and submodular. If a partition
attaining $f(Q)$ has at least two parts, then $f(Q)\ge2(m+t)$.
\end{lemma}

\begin{proof}
If $Q$ contains an output, $Y(Q)$ contains an output and misses
$p^-$. By Step~2 of $\solve$, $b(Q)\ge d_B(Y(Q))\ge\beta$.
If $Q$ has no output, it contains a request and the last term
of~\eqref{eq:base} is at least $\lambda$. In either case
$g(Q)\ge m+t$ since $\beta\ge\lambda-m$. The two lower bounds
on partition costs follow.

We next show that for nonempty $Q_1\cap Q_2$ we have
\[
 g(Q_1)+g(Q_2)\ge g(Q_1\cup Q_2)+g(Q_1\cap Q_2).
\]
The constant contribution of $T'$ to
$|I(Q)|$ cancels. For each vertex outside $T'\cup\{p\}$, its
input is included precisely when $Q$ meets a specified set of
coordinates. This indicator is submodular, as can be seen by
considering whether neither, one or both of $Q_1,Q_2$ meet
that set. The next two terms of~\eqref{eq:base} are modular,
that is, they satisfy the inequality with equality. Each term
of the last sum is $\lambda$ times the cut indicator of the arc
from $r_{uv}$ to $u^+$ on $\Omega$. Hence it is submodular too.
The constant in~\eqref{eq:g} cancels since the intersection is
nonempty.

Take optimal partitions of two sets $Q_1,Q_2$ and consider all
their parts with multiplicities. If two parts intersect and neither
contains the other, replace them by their intersection and union.
The total cost does not increase. For two such parts $P,P'$, the sum of the squared sizes of
the parts increases by $2|P\setminus P'|\,|P'\setminus P|>0$.
The number of parts stays fixed and each size is at most
$|\Omega|$, so the process stops.
In the resulting collection, intersecting sets are nested. Each
element has retained its multiplicity, which is two on $Q_1\cap Q_2$
and one on their symmetric difference. Taking one copy of each
distinct maximal set partitions $Q_1\cup Q_2$. The remaining
sets partition $Q_1\cap Q_2$. This proves the submodularity
inequality for $f$, including when the intersection is empty.
\end{proof}

\subsection{From sets to nonnegative vectors}\label{sec:lovasz}

For a nonnegative vector $x$ indexed by $\Omega$ put
$Q_z(x)=\{i\in\Omega:x_i\ge z\}$. We use the Lov\'asz
extension~\cite{lovasz} of $f$, given by
\[
 \vol(x)=\int_0^\infty f(Q_z(x))\,dz .
\]
This is a finite sum. In fact, if the distinct positive entries
of $x$ are $a_1<\cdots<a_s$ and $a_0=0$, then
$\vol(x)=\sum_{j=1}^s(a_j-a_{j-1})f(Q_{a_j}(x))$.
We use the same notation $\widehat g$ for the extension of $g$.
We first use the ordering argument from Lemma~\ref{lem:ordermarg}
to prove subadditivity.

\begin{lemma}\label{lem:lovasz}
For nonnegative vectors $x,x'$ we have
$\vol(x+x')\le\vol(x)+\vol(x')$.
\end{lemma}

\begin{proof}
Fix an ordering of $\Omega$. Assign to each $i$ the number
$c_i=f(P_i\cup\{i\})-f(P_i)$, where $P_i$ consists of the
elements preceding $i$. For any $Q\subseteq\Omega$,
submodularity gives $c_i\le f((P_i\cap Q)\cup\{i\})-f(P_i\cap Q)$
for each $i\in Q$. Summing in the chosen order gives
$\sum_{i\in Q}c_i\le f(Q)$, with equality for every prefix.
Applying this inequality to $Q_z(x)$ and summing over the
intervals between consecutive heights gives $\sum_i c_i x_i\le
\vol(x)$. Equality holds for an ordering by nonincreasing $x_i$.
Choose such an ordering for $x+x'$ and apply the inequality
separately to $x$ and $x'$ to obtain the result.
\end{proof}

We explain how to use $\vol$ in a linear program of polynomial
size. This is important since~\eqref{eq:partition} itself uses
all partitions of a set. For each $a\in\Omega$ introduce a
nonnegative vector $z^a$ on $\Omega$ and impose
\begin{equation}\label{eq:anchor}
 \sum_{a\in\Omega}z^a_i=x_i\quad(i\in\Omega),\qquad
 z_i^a\le z_a^a\quad(i,a\in\Omega).
\end{equation}
The role of $a$ is to ensure that every nonempty level set of
$z^a$ contains $a$.

\begin{lemma}\label{lem:compact}
For every nonnegative vector $x$,
\[
 \vol(x)=\min\left\{\sum_{a\in\Omega}\widehat g(z^a):
        z^a\ge0\text{ and \eqref{eq:anchor} holds}\right\}.
\]
The minimum on the right can be expressed by a linear program
of size polynomial in the input length.
\end{lemma}

\begin{proof}
We first describe the cost of a vector $z=z^a$ in
\eqref{eq:anchor}. Every nonempty level set pays the same constant
$2m+t-\lambda$ in~\eqref{eq:g}. Its contribution to the sum over
heights is $(2m+t-\lambda)z_a$.

For each $v\ne p$ put
\[
 M_v(z)=
 \begin{cases}
 z_a, & v\in T',\\
 \max\bigl(\{z_{v^+}\}\cup
    \{z_{u^+}:u\in N_B(v)\setminus\{p\}\}
       \cup\{z_{r_{uv}}:(u,v)\in\Del\}\bigr), & v\notin T'.
 \end{cases}
\]
By~\eqref{eq:inputs}, the total height for which $v^-$ is
included equals $M_v(z)$. Writing $[s]_+=\max\{s,0\}$, the
remaining contribution is
\begin{equation}\label{eq:explicit}
 \sum_{v\ne p}M_v(z)-\sum_{v\ne p}z_{v^+}
    +\sum_{u\in N_B(p)}z_{u^+}
    +\lambda\sum_{(u,v)\in\Del}\plus{z_{r_{uv}}-z_{u^+}}.
\end{equation}
For the last term, a request is present without its output
precisely on the levels strictly above $z_{u^+}$ and at most
$z_{r_{uv}}$.

These expressions are sums of linear terms and maxima of linear
terms with nonnegative coefficients. For each maximum introduce
a variable and lower bound it by each of the terms being
maximized. Minimization realizes the correct value. In particular this implements
the positive parts in~\eqref{eq:explicit}. The possibly negative
coefficient of $z_a$ occurs in a linear term and causes no
difficulty. We use polynomially many variables and constraints
for each of $|\Omega|$ vectors. Also, for a fixed $a$, the given
formula for $\widehat g$ is subadditive on the vectors with
maximum at $a$, since a maximum of linear forms is subadditive.

We now prove the equality. For any decomposition in
\eqref{eq:anchor}, Lemma~\ref{lem:lovasz} and $f\le g$ give
$\vol(x)\le\sum_a\vol(z^a)\le\sum_a\widehat g(z^a)$.
Conversely, take the positive heights $a_1,\ldots,a_s$ of $x$
as above. Initially all vectors are zero. For each $j$, take
a partition attaining $f(Q_{a_j}(x))$. For each part $P$ of
this partition choose $a\in P$ and add
$(a_j-a_{j-1})\mathbf{1}_P$ to $z^a$, where $\mathbf{1}_P$ is
the indicator of $P$. All these additions preserve $z_i^a\le z_a^a$.
Each coordinate $i$ receives exactly $x_i$ in total. By the
subadditivity just proved, the total cost is at most the sum of
the costs of these additions, which is
$\sum_{j=1}^s(a_j-a_{j-1})f(Q_{a_j}(x))=\vol(x)$. For $x=0$
take all vectors zero. This proves the reverse inequality.
\end{proof}

\subsection{Computing the links to branch on}\label{sec:mark}

For $d\in\{1,\ldots,m\}$ set $C_d=(m+1)16^{d-1}$ and put
$K_0=2m+2t+1$. For each $i\in\Omega$ and $1\le d\le m$ introduce
a variable $0\le x_{i,d}\le 1+w(L)$. Denote by $x_d$ the vector
in layer $d$. For $uv\in L$, let $w_{uv}=w(uv)$.
We minimize the following function.
\begin{align}
 \Phi(x)={}&
 \sum_{d=1}^m C_d\left(\vol(x_d)-K_0\sum_{v\in T'}x_{v^+,d}\right)
 \label{eq:obj}\\
 &+\sum_{(u,v)\in\calD}\plus{x_{v^+,1}-w_{uv}}\notag\\
 &+\sum_{d=2}^m C_d\sum_{(u,v)\in\Del}
     \plus{x_{u^+,d}-w_{uv}-x_{r_{uv},d-1}}.\notag
\end{align}
Among the minimizers choose one maximizing $\sum_{i,d}x_{i,d}$.
For every $(u,v)\in\calD$ mark the link $uv$ if $x_{v^+,1}>w_{uv}$.
This completes the procedure $\marklinks$ for the pair $(p,S)$.
The set $\calC$ in Step~3 of $\solve$ is the union of the marked
links over all pairs listed in Section~\ref{sec:left}.

We call the terms in the second line of~\eqref{eq:obj} the
\emph{demand terms}. The terms in the last line are indexed by
an orientation and two consecutive layers. We call them the
\emph{terms between layers}. For $(u,v)\in\Del$, the term in
layer $d$ charges for the amount by which $x_{u^+,d}$ exceeds
$w_{uv}+x_{r_{uv},d-1}$. The two orientations of a link give
two different terms.

\begin{lemma}\label{lem:markcount}
For a fixed pair $(p,S)$ we can compute the marked links in
polynomial time. Their number is at most $K_0t\sum_{d=1}^m C_d$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:compact}, each occurrence of $\vol$ can be
implemented by a separate linear program with the corresponding
$x_d$ as variables. Each remaining positive part is implemented by
a variable bounded below by zero and by its argument. The resulting
linear program has polynomial size, since $m\le k\le |L_{\rm orig}|$,
where $L_{\rm orig}$ is the original link set, and
$|\Omega|\le n+2|L|$. The numbers $C_d$ have $O(k)$ bits.
The weights and the upper bound on $x$ have polynomial bit length.
The minimum exists since $\Phi$ is continuous on a compact box.
We solve this rational linear program exactly in polynomial time
and then fix its optimum value and maximize $\sum_{i,d}x_{i,d}$
by a second linear program~\cite{schrijver}. In particular, the
comparisons used to mark links can be made exactly.

Let $b_0$ be the number of marked links. If all coordinates are
zero, there is nothing to prove. Otherwise decrease every positive
coordinate by a common $\epsilon>0$ smaller than every positive
coordinate and every positive demand term. In each layer, this
removes an interval of length $\epsilon$ from the bottom of the
level sets, or leaves the zero vector unchanged. Since $f$ is
nonnegative, the contribution of $\vol$ cannot increase. For a
term between layers, if its first coordinate is positive, its
argument cannot increase. If that coordinate is zero, the term
remains zero since $w_{uv}>0$. Each marked demand term decreases
by $\epsilon$. The only possible increase comes from the negative
linear terms and is at most $\epsilon K_0t\sum_d C_d$.
Optimality therefore gives $b_0\le K_0t\sum_d C_d$.
\end{proof}

Since $m\le k$, $t\le 2k+1$ and
$\sum_{d=1}^m C_d=(m+1)(16^m-1)/15$, the bound for one pair is
$2^{O(k)}$. It remains to show that a good pair marks $y$.
The next two sections are devoted to this assertion.

\section{Why an optimum link is marked}\label{sec:proof}

Fix a good pair $(p,S)$, and let $x$ be the solution chosen by
$\marklinks$. We recall that $X$ is the optimum completion,
$y=ab\in X$, $F_0=X\setminus\{y\}$, and $O=U^*$. We will prove
that $x_{b^+,1}>w_y$, where $w_y=w(y)$. To do so, we associate
a value with each coordinate of each layer using the family
$\calF$ of Section~\ref{sec:moves}. We will show that $x$ is at
least this value in every coordinate.

\subsection{A lower bound on the values we need}

For $F\in\calF$ define
\[
 P_F=\{u^+:u^+\in W_F\}\cup
 \{r_{uv}:(u,v)\in\Del,\ u^+,v^-\in W_F\}.
\]
This is a subset of $\Omega$ since $W_F\subseteq O$ and
$O$ has no port of $S$.
The set $P_F$ contains an output of $T'$ by~\eqref{eq:pins},
as $d_B(W_F)\le h$ and $p^+\notin O$.

Let $\Theta=w(X)+1$. For each $i\in\Omega$ and $1\le d\le m$ put
\begin{equation}\label{eq:comparison}
 R_{i,d}=\max\bigl(\{0\}\cup
     \{\Theta-w(F): F\in\calF,\ |F|\le m-d,\ i\in P_F\}\bigr).
\end{equation}
We have $R_{i,d}\le1+w(L)$. Whenever $R_{i,d}>0$, the set attaining
the maximum is unique, since the weights of distinct sets are
different. By Lemma~\ref{lem:first}, $b^+\in W_0$, and
$|F_0|\le m-1$. Hence
\begin{equation}\label{eq:pivotvalue}
 R_{b^+,1}\ge \Theta-w(F_0)=w_y+1 .
\end{equation}
Notice that this inequality also holds if $|X|<m$.

Suppose for a contradiction that $\delta=\max_{i,d}(R_{i,d}-x_{i,d})$
is positive. We increase all coordinates attaining $\delta$ by a
common $\epsilon>0$. We call them the \emph{rising coordinates}.
Each is strictly below its upper bound. The change in the objective
is linear in $\epsilon$ for all sufficiently small positive
$\epsilon$, since the order of the coordinates in a layer and
the signs of the arguments of positive parts then stay fixed
after resolving ties in the direction of the increase. We call
the coefficient of $\epsilon$ the \emph{change per unit}.
In particular, at argument zero the change per unit of a positive
part is the positive part of the change of its argument.

In a fixed layer $d$, put the rising coordinates with the same
maximizing set $F$ in~\eqref{eq:comparison} into a group $(F,d)$.
For each group we write
\[
 W=W_F,\qquad P=P_F,\qquad
 D=\{i:(i,d)\text{ belongs to this group}\},\qquad Q=P\setminus D.
\]
Here and below we form groups only for nonempty $D$. All entries
of $D$ have the same value $\alpha=\Theta-w(F)-\delta$ in $x_d$.

\begin{lemma}\label{lem:change}
Every coordinate of $Q$ has value strictly greater than $\alpha$
in layer $d$. The change per unit of $\vol(x_d)$ is at most the sum
of $f(P)-f(Q)$ over the groups in layer $d$.
\end{lemma}

\begin{proof}
For $i\in P$ the set $F$ gives $R_{i,d}\ge\Theta-w(F)$. By the
definition of $\delta$, $x_{i,d}\ge\alpha$. In case of equality
we must have $R_{i,d}=\Theta-w(F)$ and $(i,d)$ must be rising.
Uniqueness then implies $i\in D$. This proves the first assertion.

Let $J=\{i:x_{i,d}>\alpha\}$. At height $\alpha$ the rising
coordinates are precisely those in $D$, since distinct groups
in the same layer have different values of $\alpha$. The interval
immediately above $\alpha$ of length $\epsilon$ changes its level
set from $J$ to $J\cup D$. This also holds if $\alpha=0$. These
intervals are disjoint for different groups when $\epsilon$ is
sufficiently small, and there are no other changes. Since
$Q\subseteq J$ and $D\cap J=\emptyset$, submodularity gives
\[
 f(J\cup D)-f(J)\le f(Q\cup D)-f(Q)=f(P)-f(Q).
\]
Summing over the intervals proves the second assertion.
\end{proof}

\subsection{Terms corresponding to links}

We first bound the increase in the demand terms. We then consider
the contributions from consecutive layers. We use the same
orientation for indexing a term throughout the proof.

\begin{lemma}\label{lem:demand}
The total change per unit of the demand terms is at most $m$.
\end{lemma}

\begin{proof}
Consider a term for $(u,v)\in\calD$ that increases. The coordinate
$(v^+,1)$ is rising in a group $(F,1)$ with $v^+\in W_F$ and
$x_{v^+,1}\ge w_{uv}$. Since $u\in S$, we have $u^-\notin O$.
If $uv\in F$, it crosses $O$ and so belongs to $F_0$ by
Lemma~\ref{lem:moves}. Otherwise, by the same lemma applied to
$(v,u)$, the set $F\cup\{uv\}$ is a completion. Moreover,
\[
 w(F)+w_{uv}\le w(F)+x_{v^+,1}=\Theta-\delta< w(X)+1.
\]
By integrality and the uniqueness of the optimum, this completion
is $X$. Thus every increasing demand term corresponds to a distinct
link of $X$. Each increases by one per unit, so their total
increase per unit is at most $|X|\le m$.
\end{proof}

For $d\ge2$, consider a term
$C_d\plus{x_{u^+,d}-w_{uv}-x_{r_{uv},d-1}}$ between layers.
We distribute its change per unit among groups as follows.
\begin{itemize}
\item If the argument is strictly positive, assign $+C_d$ to the
group of $(u^+,d)$ if it rises, and $-C_d$ to the group of
$(r_{uv},d-1)$ if it rises. If both rise, make both assignments.
\item If the argument is zero, assign $+C_d$ to the group of
$(u^+,d)$ only if it rises and $(r_{uv},d-1)$ does not rise.
In all other cases with argument zero make no assignment.
\item If the argument is negative, make no assignment.
\end{itemize}
The sum of these assignments is exactly the change per unit of
the term. In particular the case of two rising coordinates at
a zero argument is different from their case at a positive argument.

\begin{lemma}\label{lem:positive}
For a group $(F,d)$ let $c$ be the number of arcs of links of $F$
leaving $W_F$ whose tails belong to $D$. The positive assignments
to this group from the terms between layers total at most $C_dc$.
\end{lemma}

\begin{proof}
There is no such positive assignment for $d=1$. For $d\ge2$,
consider $(u,v)\in\Del$ with $u^+\in D$. In particular $u^+\in W$
and $|F|\le m-2$. We show that a positive assignment is possible
only when $uv\in F$ and $v^-\notin W$.

Suppose first that $v^-\in W$. Then $r_{uv}\in P_F$ and $F$
is also eligible in layer $d-1$. Since $w_{uv}>0$, we have
$x_{r_{uv},d-1}\ge\Theta-w(F)-\delta=\alpha>
x_{u^+,d}-w_{uv}$. Hence the argument is negative.

Suppose next that $uv\notin F$ and $v^-\in O\setminus W$.
We may add $uv$ by Lemma~\ref{lem:moves}. The new least shore
contains $u^+$ and $v^-$, so $F\cup\{uv\}$ witnesses
\[
 R_{r_{uv},d-1}\ge\Theta-w(F)-w_{uv}.
\]
Thus $x_{r_{uv},d-1}\ge\alpha-w_{uv}$. If equality holds,
$R_{r_{uv},d-1}-x_{r_{uv},d-1}\ge\delta$, so this coordinate
rises as well. Neither case gives a positive assignment.

Finally suppose $uv\notin F$ and $v^-\notin O$. Then
$F\cup\{uv\}$ is a completion. It does not contain $y$, since
$y\notin F$ and $y$ has an endpoint in $S$, whereas both endpoints
of $uv$ are outside $S$. It is therefore more expensive than $X$,
so $w(F)+w_{uv}\ge\Theta$. It follows that
$x_{u^+,d}=\Theta-w(F)-\delta<w_{uv}$. This also gives no positive
assignment. We have exhausted all cases other than the $c$ arcs
specified in the statement.
\end{proof}

\subsection{The contribution of a group}\label{sec:groups}

We now bound the contribution of each group to the first and
third lines of~\eqref{eq:obj}. In the first line, assign to
$(F,d)$ the upper bound
\[
 C_d\left(f(P)-f(Q)-K_0|\{v\in T':v^+\in D\}|\right).
\]
This is valid by Lemma~\ref{lem:change}. Add the signed
contributions assigned to this group from the third line.
Denote the resulting quantity by $\Gamma(F,d)$.

We first compare the projected sets $P,Q$ with the shores in
$B$. Here we use the fact that we pay for each required input
only once.

\begin{lemma}\label{lem:compare}
For every group, $g(P)\le 2m+2t-1-d_F(W)$. Suppose no $T'$ output
is in $D$ and $f(Q)=g(Q)$. Then $Q$ is nonempty, and the shore
$Z=Y(Q)\cap W$ is normalized, admissible and contains every port
of $T$ in $W$. Moreover,
\begin{equation}\label{eq:comp}
 f(P)-f(Q)\le d_B(W)-d_B(Z).
\end{equation}
\end{lemma}

\begin{proof}
Recall that $P$ contains a $T'$ output. Consider $W$ with all missing
inputs of $T'$ added to it. This increases the capacity by at most
$t$, since each added input has only one outgoing gate. The shore
still misses $p^-$ and has exactly the outputs of $P$. It contains
all inputs requested by $P$, and every such request has its own
output in $P$. By Lemma~\ref{lem:lift}, $b(P)\le d_B(W)+t$.
Since $d_B(W)=\lambda-1-d_F(W)$, this gives the
first assertion using~\eqref{eq:g}.

Suppose now that no $T'$ output is in $D$. Then $Q$ retains all
$T$ outputs of $W$, including at least one. The shore
$Y(Q)$ also contains every input of $T'$ by construction. There
is no port of $p$ in $W$. Thus $Z$ retains all required ports,
contains an output and misses $p^-$. It is normalized as both
$Y(Q)$ and $W$ are normalized.

We have $f(P)-f(Q)\le g(P)-g(Q)=b(P)-b(Q)$ under the assumptions
of the lemma. Put $Y=Y(Q)$. The
shore $Y\cup W$ has exactly the outputs of $P$, contains the
inputs of $T'$ and the inputs requested by $P$, and misses $p^-$.
No request of $P$ incurs the last term in~\eqref{eq:base}.
By Lemma~\ref{lem:lift}, $b(P)\le d_B(Y\cup W)$, whereas
$b(Q)\ge d_B(Y)$. Submodularity gives
\[
 b(P)-b(Q)\le d_B(Y\cup W)-d_B(Y)
          \le d_B(W)-d_B(Y\cap W).
\]
This proves~\eqref{eq:comp}.
\end{proof}

The next lemma describes precisely the cases in which the bound
for a group may fail to be negative. It also defines a directed
graph $\mathcal H$ on groups. Initially, there are no edges.
We will omit certain groups called \emph{neutral} from the graph.
Every edge will go from a group in layer $d$ to one in layer $d+1$.

\begin{lemma}\label{lem:group}
The groups can be classified and the edges of $\mathcal H$ chosen
so that the following hold.
\begin{enumerate}
\item Every neutral group has only requests in $D$ and satisfies
$\Gamma(F,d)\le0$. The vertices of $\mathcal H$ are the other groups.
\item For each vertex $(F,d)$ of outdegree $j(F,d)$ we have
$\Gamma(F,d)\le C_d(j(F,d)-1)$.
\item Every edge from $(F,d)$ is labeled by a link $e=uv\in F$
with an orientation $(u,v)$ and ends at $(F\setminus\{e\},d+1)$.
It corresponds to a deletion as in Lemma~\ref{lem:moves}.
At its starting group we have
\begin{equation}\label{eq:exception}
 u^+\in Z,\qquad v^-\in W\setminus Z,\qquad
 r_{uv}\in D,\qquad Z=Y(Q)\cap W .
\end{equation}
The output $u^+$ belongs to the rising set of the ending group.
Distinct edges leaving a group have distinct link labels.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a group $(F,d)$ and write $c$ as in Lemma~\ref{lem:positive}.
We have $c\le d_F(W)$. Until we account for negative assignments,
an upper bound on $\Gamma(F,d)/C_d$ is
\begin{equation}\label{eq:firstbound}
 f(P)-f(Q)-K_0|\{v\in T':v^+\in D\}|+c .
\end{equation}

\stephead{A rising terminal output or a partition with several parts.}
If $D$ contains a $T'$ output, Lemma~\ref{lem:compare} and
$f(Q)\ge0$ bound~\eqref{eq:firstbound} by
$2m+2t-1-K_0\le-1$. Otherwise $Q$ is nonempty. If some optimal
partition of $Q$ has at least two parts, then $f(Q)\ge2(m+t)$
by Lemma~\ref{lem:submod}. Hence~\eqref{eq:firstbound} is at most
$2m+2t-1-2(m+t)=-1$. In both cases keep the group as a vertex
and give it no outgoing edge.

\stephead{The case $Z=W$.}
In all remaining cases $f(Q)=g(Q)$ and we use
Lemma~\ref{lem:compare}. If $Z=W$, every output of $W$ belongs
to $Q$, so $D$ consists only of requests. In particular $c=0$.
By~\eqref{eq:comp}, the expression in~\eqref{eq:firstbound} is
at most zero. These and only these groups are neutral.

\stephead{The case $Z\subsetneq W$.}
Keep this group as a vertex. Let $\calA_Z$ be the set of unblocked
internal orientations of $F$ crossing $Z$. Each arc of $F$ leaving
$Z$ either leaves $W$ as well or is an internal orientation.
In the former case its tail does not belong to $D$, since the
outputs of $Z$ are in $Q$. In the latter case it is counted in
$b_Z$ of Lemma~\ref{lem:blocked} or belongs to $\calA_Z$. Thus
$d_F(Z)\le d_F(W)-c+b_Z+|\calA_Z|$. Using $d_{B+F}(W)=\lambda-1$
and Lemma~\ref{lem:blocked} gives
\begin{align}
 f(P)-f(Q)+c
 &\le d_B(W)-d_B(Z)+c\notag\\
 &\le \lambda-1-d_F(W)-(\lambda+b_Z)+d_F(Z)+c\notag\\
 &\le |\calA_Z|-1 .\label{eq:beforecredit}
\end{align}

Consider $(u,v)\in\calA_Z$ and let $e=uv$. Since $u^+\in Z$
and $v^-\in W\setminus Z$, both endpoints avoid $S$ and
$(u,v)\in\Del$. We claim that $r_{uv}\in D$. Indeed, $r_{uv}\in P$
by the definition of an internal orientation. If $r_{uv}\in Q$, it would
force $v^-\in Y(Q)$ and hence $v^-\in Z$, a contradiction.

We may delete $e$ by Lemma~\ref{lem:moves}. Put $F'=F\setminus\{e\}$.
We have $d+1\le m$ since $F$ is nonempty, and
$|F'|\le m-(d+1)$. The new least shore contains $u^+$. Thus
\begin{align}
 R_{u^+,d+1}&\ge \Theta-w(F')=\Theta-w(F)+w_e,\notag\\
 x_{u^+,d+1}&\ge R_{u^+,d+1}-\delta\ge\alpha+w_e,
 \label{eq:deleteprice}
\end{align}
where $w_e=w(e)$. Recall that $x_{r_{uv},d}=\alpha$.

If the last bound in~\eqref{eq:deleteprice} is strict, then the
term between these layers for $(u,v)$ has positive argument.
Since $(r_{uv},d)$ rises, the group receives $-C_{d+1}$.
This removes at least one unit from~\eqref{eq:beforecredit}
in units of $C_d$. This remains true if the other coordinate
also rises, since its positive assignment was considered at its
own group. Distinct orientations give distinct terms. A term
cannot give this negative assignment to two groups,
since its second coordinate belongs to only one rising group.

If $x_{u^+,d+1}=\alpha+w_e$, both inequalities in
\eqref{eq:deleteprice} are equalities. Hence $(u^+,d+1)$ rises,
with unique maximizing set $F'$. Draw an edge from $(F,d)$ to
$(F',d+1)$ labeled by $e$ with orientation $(u,v)$. The ending
group contains a rising output and therefore is not neutral.
There is no negative assignment from this term at equality.

At most one orientation of any link crosses $Z$, by normalization.
Thus all outgoing labels are distinct. Of the $|\calA_Z|$ units
in~\eqref{eq:beforecredit}, at most $j(F,d)$ remain after counting
the negative assignments. This proves all the statements.
\end{proof}

\section{Counting the edges between groups}\label{sec:forest}

We complete the proof that $y$ is marked. Recall that $C_d=(m+1)16^{d-1}$.
We need only consider the nonneutral groups, which are the vertices
of $\mathcal H$. By Lemma~\ref{lem:group}, the contribution of a
vertex with no outgoing edge is at most $-C_d$, and that of a vertex with one
outgoing edge is at most zero. A group with two or more outgoing
edges may have a positive contribution. In this section we show
that the groups with no outgoing edges suffice to account for all
these positive contributions.

\subsection{A forest on the groups}

Call the vertices of $\mathcal H$ of outdegree zero \emph{roots}.
For each vertex that is not a root, select one outgoing edge as
follows. Process the layers in decreasing order. Each root is
assigned to itself. At a vertex with outgoing edges, each of its
out-neighbors has already been assigned a root. Select an edge
whose out-neighbor is assigned a root of largest layer, breaking
ties arbitrarily. Assign the vertex to this root.

The selected edges form a forest directed towards the roots. Indeed,
each vertex has at most one selected outgoing edge and layers
strictly increase along the edges. Following selected edges gives
a unique root, and two adjacent vertices of the selected graph
have the same root. Hence each component with $s$ vertices has
one root and $s-1$ edges. Let $\calR$ be the set of roots.
For a group $(F,d)$ we call $d$ its layer. For a root $(R,r)$ we
distinguish the set of links $R$ from its layer $r$.

Give an unselected edge starting in layer $d$ weight $C_d$, and
write $L_d$ for the number of such edges. By subtracting one
outgoing edge at each vertex other than a root we get
\begin{equation}\label{eq:account}
 \sum_{(F,d)\in V(\mathcal H)} C_d(j(F,d)-1)
 = -\sum_{(R,r)\in\calR}C_r+\sum_{d=1}^{m-1} C_d L_d .
\end{equation}
We first establish how an unselected edge distinguishes two roots.
Figure~\ref{fig:roots} illustrates the two paths we compare. Both
start with the same set $F$. The point is to show that the link
deleted by the unselected edge survives all the deletions along
the selected path.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 group/.style={draw=baseblue,fill=baseblue!4,rounded corners=2pt,
               minimum width=2.25cm,minimum height=7mm,inner sep=3pt},
 root/.style={group,fill=baseblue!12},
 chosen/.style={draw=baseblue,thick,-{Stealth[length=5pt]}},
 other/.style={draw=added,dashed,thick,-{Stealth[length=5pt]}}]
\node[group] (F) at (0,0) {$(F,d)$};
\node[group] (A) at (4.55,.95) {$(F\setminus\{f\},d+1)$};
\node[group] (B) at (4.55,-.95) {$(F\setminus\{e\},d+1)$};
\node[root] (R) at (10.15,.95) {$(R,r)$};
\node[root] (P) at (9.1,-.95) {$(R',r')$};
\draw[chosen] (F) -- node[above,sloped] {delete $f$} (A);
\draw[other] (F) -- node[below,sloped,text=added] {delete $e$} (B);
\draw[chosen] (A) -- node[above] {selected path} (R);
\draw[chosen] (B) -- node[below] {selected path} (P);
\node[right] at (R.east) {$e\in R$};
\node[right] at (P.east) {$e\notin R'$};
\end{tikzpicture}
\caption{The solid arrows follow selected edges. The dashed edge
deletes $e$ and leads to a root of layer $r'\le r$. We show in
Lemma~\ref{lem:label} that the path starting with the deletion of
$f$ retains $e$, even if the opposite orientation of $e$ is
considered later.}\label{fig:roots}
\end{figure}

\begin{lemma}\label{lem:label}
Consider an unselected edge from $(F,d)$ to
$(F\setminus\{e\},d+1)$ labeled by $e=uv$ with orientation $(u,v)$.
Let $(R,r)$ and $(R',r')$ be the roots assigned to its starting
and ending vertices, respectively. Then
\begin{align*}
 &r\ge r'>d,\qquad e\in R\setminus R',\\
 &|R\setminus R'|\le r'-d,\qquad |R'\setminus R|\le r-d .
\end{align*}
For a fixed starting layer $d$, each link labels at most two
unselected edges.
\end{lemma}

\begin{proof}
Our choice of the selected edge gives $r\ge r'$, and $r'\ge d+1$.
Each step towards a root deletes exactly one link. Thus both
$R,R'$ are subsets of $F$, with $|F\setminus R|=r-d$ and
$|F\setminus R'|=r'-d$. This proves both difference bounds.
The unselected edge deletes $e$ at the first step to $R'$, so
$e\notin R'$.

We show that $e$ is never deleted on the selected path from
$(F,d)$ to $(R,r)$. By Lemma~\ref{lem:group} the first edge on
this path has a different label. Suppose that the path deletes
$e$ later, at a group $(F_1,d_1)$. We have $F_1\subsetneq F$ and
$w(F_1)<w(F)$ by positivity. Also $W_{F_1}\subseteq W_F$ by
Lemma~\ref{lem:moves} applied to the deletions on the path.
In particular $F_1$ is eligible in the earlier layer $d$.

Let $D,Q,W,Z$ be the sets for the original group $(F,d)$.
By~\eqref{eq:exception}, $r_{uv}\in D$ and
$v^-\in W\setminus Z$. If the later deletion uses $(u,v)$, then
$u^+,v^-\in W_{F_1}$, so $r_{uv}\in P_{F_1}$. This gives
\[
 R_{r_{uv},d}\ge\Theta-w(F_1)>\Theta-w(F),
\]
contradicting the choice of $F$ for this rising coordinate.
If the later deletion uses $(v,u)$, we have $v^+\in W_{F_1}$
and hence $v^+\in P_F$. Now
$R_{v^+,d}\ge\Theta-w(F_1)>\Theta-w(F)$. Thus $v^+$ cannot belong
to $D$ and belongs to $Q$. The normalized shore $Y(Q)$ contains
$v^-$, so $v^-\in Y(Q)\cap W=Z$, again a contradiction. This
establishes $e\in R$ in either case.

Finally, at layer $d$ the orientation $(u,v)$ requires that
$(r_{uv},d)$ be rising in the starting group. This coordinate
has a unique group. Each group uses a link label at most once,
and there are only two orientations. This proves the last claim.
\end{proof}

\subsection{An auxiliary counting lemma}

For a fixed layer $d$, each unselected edge now gives an ordered
pair of roots and a label in the difference of their link sets.
We need a bound that depends on the numbers of roots at the
different distances from $d$. We prove the following counting
lemma separately.

\begin{lemma}\label{lem:elimination}
Let $J$ be a directed multigraph. Each vertex $v$ has a finite set
$A_v$ and a positive integer level $i_v$. Let $n_j$ denote the
number of vertices at level $j$. Assign pairwise distinct labels
to the arcs of $J$. Suppose each arc $a$ from $u$ to $v$ with
label $\ell(a)$ satisfies
\begin{equation}\label{eq:level}
 i_u\ge i_v,\quad \ell(a)\in A_u\setminus A_v,\quad
 |A_u\setminus A_v|\le i_v,\quad |A_v\setminus A_u|\le i_u.
\end{equation}
Then $|E(J)|\le \sum_{j\ge1}3j2^{j-1}n_j$.
\end{lemma}

\begin{proof}
We remove the vertices in increasing order of level. Some arcs
will be redirected. Their labels will stay distinct. At the start
of level $j$ put $D_j=2^{j-1}$. We maintain the level and label
conditions of~\eqref{eq:level} and the bounds
\[
 |A_u\setminus A_v|\le D_j i_v,\qquad
 |A_v\setminus A_u|\le D_j i_u .
\]
These conditions hold for $j=1$. We show that we discard at most
$3D_j j n_j$ arcs when removing the vertices of level $j$.

\stephead{Both endpoints at level $j$.}
Take a spanning forest of the underlying undirected graph of
the arcs with both endpoints at this level. The label of every
such arc $uv$ belongs to the symmetric difference of the sets
at the endpoints of some forest edge. To see this, follow the
forest path from $u$ to $v$. The label belongs to the first set
and is missing from the last one, so its membership changes on
some edge. Each forest edge accounts for at most $2D_jj$ elements
of a symmetric difference. There are at most $n_j$ forest edges.
Since all labels are distinct, we discard at most $2D_jj n_j$
arcs of this type.

\stephead{Only one endpoint at level $j$.}
All remaining arcs incident to this level enter it. Fix a vertex
$v$ of level $j$ with at least one incoming arc. Among its
in-neighbors choose $a$ of minimum level. Discard every arc
entering $v$ whose label belongs to $A_a\setminus A_v$. There
are at most $D_jj$ such arcs. For any other arc $uv$, the label
lies in $A_u\setminus A_v$ and is absent from $A_a$, so it
belongs to $A_u\setminus A_a$. Redirect this arc to $ua$ with
the same label. In particular $u\ne a$ and $i_u\ge i_a>j$.
For the two new difference bounds we have
\begin{align*}
 |A_u\setminus A_a|
 &\le |A_u\setminus A_v|+|A_v\setminus A_a|
       \le D_j j+D_j i_a\le 2D_j i_a,\\
 |A_a\setminus A_u|
 &\le |A_a\setminus A_v|+|A_v\setminus A_u|
       \le D_j j+D_j i_u\le 2D_j i_u.
\end{align*}
Thus the redirected arcs satisfy the conditions for the next
level. No redirected arc is incident to level $j$. The number
discarded in this step is at most $D_jj n_j$ over all choices
of $v$.

The arcs with both endpoints above $j$ which have not been
redirected also satisfy the new bounds. We may therefore remove
level $j$ and continue with $D_{j+1}=2D_j$. Every original label
is discarded once by the end of the process. Summing the two
bounds over all levels proves the lemma.
\end{proof}

\begin{lemma}\label{lem:forest}
The total weight of the unselected edges is at most
$\frac{24}{49}\sum_{(R,r)\in\calR}C_r$.
\end{lemma}

\begin{proof}
Fix a starting layer $d$. Form a directed multigraph with one
vertex for each root $(R,r)$ with $r>d$. Give it set $R$ and
level $r-d$. Each unselected edge starting in layer $d$ gives
an arc from the root assigned to its starting vertex to the
root assigned to its ending vertex, with the same link label.
By Lemma~\ref{lem:label} the two roots are distinct and the arc
satisfies~\eqref{eq:level}. Keep one arc of each label. Since
each label occurred at most twice, at least $L_d/2$ arcs remain.
Let $n_{d,j}$ be the number of roots in layer $d+j$. Applying
Lemma~\ref{lem:elimination} gives
\[
 L_d\le \sum_{j=1}^{m-d}6j2^{j-1}n_{d,j}.
\]
A root in layer $r$ contributes to this bound at layer $d<r$
with $j=r-d$. Since $C_{r-j}=C_r/16^j$, changing the order of
summation gives
\begin{align*}
 \sum_{d=1}^{m-1}C_d L_d
 &\le \sum_{(R,r)\in\calR} C_r
          \sum_{j=1}^{r-1}\frac{6j2^{j-1}}{16^j}\\
 &\le \sum_{(R,r)\in\calR} C_r\cdot
       \frac{6}{16}\sum_{j\ge1}j(1/8)^{j-1}
   = \frac{24}{49}\sum_{(R,r)\in\calR} C_r .
\end{align*}
Here we used $\sum_{j\ge1}jz^{j-1}=1/(1-z)^2$ for $|z|<1$.
\end{proof}

\subsection{Completing the proof of the candidate lemma}

\begin{lemma}\label{lem:pivot}
For a good pair $(p,S)$ the vector $x$ chosen by $\marklinks$
satisfies $x_{i,d}\ge R_{i,d}$ for all $i,d$. In particular, the
link $y$ is marked.
\end{lemma}

\begin{proof}
Suppose $\delta>0$ as in Section~\ref{sec:proof}. We consider the
same simultaneous increase in all rising coordinates. If
$\mathcal H$ has at least one vertex, it has at least one root.
By Lemma~\ref{lem:group}, \eqref{eq:account} and
Lemma~\ref{lem:forest}, the change per unit from the first and
third lines of~\eqref{eq:obj} is at most
\[
 -\sum_{(R,r)\in\calR}C_r+\sum_{d=1}^{m-1}C_d L_d
 \le -\frac{25}{49}\sum_{(R,r)\in\calR}C_r<0 .
\]
The expression on the left is an integer multiple of $m+1$.
It follows that the change per unit from these two lines is at
most $-(m+1)$. By Lemma~\ref{lem:demand}, the demand terms increase
by at most $m$ per unit. Hence the objective strictly decreases,
contradicting the choice of $x$.

If $\mathcal H$ has no vertex, all groups are neutral. Only
request coordinates rise, so the demand terms do not change.
By Lemma~\ref{lem:group} the objective cannot increase. Since at
least one coordinate rises, this contradicts either minimality
of the objective or the choice of a minimizer with largest sum
of coordinates. This proves $x_{i,d}\ge R_{i,d}$ in all cases.

Finally $a\in S$ and $b\notin S$, so $(a,b)\in\calD$. By
\eqref{eq:pivotvalue}, $x_{b^+,1}\ge w_y+1>w_y$. Thus $\marklinks$
marks $y$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:candidate}]
Lemma~\ref{lem:vertexleft} gives $2^{O(k)}\log(2N)$ pairs.
If a completion exists,
then some pair is good. By Lemma~\ref{lem:pivot}, this pair marks
a link of $X$. For every pair, good or otherwise,
Lemma~\ref{lem:markcount} bounds the number of marked links by
$K_0 t(m+1)(16^m-1)/15=2^{O(k)}$. Taking their union gives the
claimed size. The pairs can be listed in time
$2^{O(k^2)}N^{O(1)}$, and the computation for each pair takes
polynomial time. This proves the lemma.
\end{proof}

\section{Correctness and running time for vertex connectivity}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:vertex}]
By Lemma~\ref{lem:signed} and the perturbation in
Section~\ref{sec:setup}, it suffices first to prove correctness for
the positive perturbed weights.

\stephead{Correctness.}
We prove by induction on $m$ that $\solve(B,L,m)$ returns an
optimum completion whenever one exists, and returns \NO\ otherwise.
If $B$ is already feasible, $\emptyset$ is optimal by positivity.
If it is infeasible and $m=0$ or $L=\emptyset$, there is no
completion. These cases include the base case. The rejection
test in Step~2 is safe since each link can increase the capacity
of a deficient shore by at most one.

Consider a call reaching Step~3. Each set returned by a successful
child augments $B+\{e\}$ with at most $m-1$ links other than $e$.
Adding $e$ to it gives a completion for the parent. Thus if there
is no completion no branch succeeds. Conversely, let $X$ be the
optimum completion. By Lemma~\ref{lem:candidate}, some branch
chooses $e\in X$. In this branch $X\setminus\{e\}$ is feasible.
The induction hypothesis gives a completion of weight at most
$w(X)-w(e)$ in that child. After adding $e$ we have a feasible
completion of weight at most $w(X)$. Taking the cheapest successful
branch therefore gives an optimum completion.

The argument in Section~\ref{sec:algorithm}
justifies each step of iterative compression and shows that the
last step solves the original instance. The perturbation preserves
optimality for the original nonnegative weights. Lemma~\ref{lem:signed}
then gives the result for all rational weights by selecting the
cheapest constructed solution using the original weights.

\stephead{Running time.}
There are at most $k$ branching steps on a root-to-leaf path.
By Lemma~\ref{lem:candidate}, the number of children at any call
is at most $2^{O(k)}\log(2N)$. The number of nodes, including
the leaves, is therefore at most $2^{O(k^2)}(\log(2N))^k$ for
$k\ge1$. The factor involving $N$ can be absorbed in the claimed
bound. Indeed, maximizing $x^ke^{-x}$ over $x\ge0$ gives
$(\ln(2N))^k\le 2N(k/e)^k$. The choice of the base of the logarithm
costs only a factor $2^{O(k)}$.

The tests at a node take polynomial time, and the candidate
computation takes time $2^{O(k^2)}N^{O(1)}$. This latter bound
is for the work at a node, including the construction of the
colorings. We multiply it by the number of nodes. Iterative
compression uses at most $|L|+1$ stages for the original list
$L$. The reduction of Lemma~\ref{lem:signed} uses at most
$2^{k+1}$ calls on instances of polynomial bit length and budget
at most $k$. The case $k=0$ is decided directly. The total
running time is $2^{O(k^2)}N^{O(1)}$.
\end{proof}

\section{Weighted connectivity augmentation in digraphs}\label{sec:directed}

We now show how to use Theorem~\ref{thm:vertex} for both directed
problems. We first define the problems and give the two cut
characterizations that we need. We then describe a construction
common to both reductions. The choice of the edges between two
cliques will determine which connectivity requirement we enforce.

Let $D$ be a simple digraph on $n$ vertices. We allow both $uv$
and $vu$, but we allow neither loops nor parallel arcs. We call
an ordered pair $uv$ of distinct vertices with $uv\notin E(D)$ a
\emph{missing arc} of $D$. The links form a set $L$ of missing
arcs. For $X\subseteq L$, let $D+X$ denote the digraph obtained
from $D$ by adding the arcs in $X$. Each link has a rational weight
given in binary. We write $w(X)=\sum_{e\in X}w(e)$. As before,
$N$ denotes the number of bits in the input.

We say that $D$ is \emph{$\lambda$-arc-connected} if, for every
ordered pair of distinct vertices $u,v$, there are at least
$\lambda$ pairwise arc-disjoint directed paths from $u$ to $v$.
We say that $D$ is \emph{$\lambda$-vertex-connected} if, for
each such pair, there are at least $\lambda$ distinct directed
paths from $u$ to $v$ that are pairwise internally vertex-disjoint.
In particular, the path consisting of the arc $uv$, if present,
can be used only once. In both definitions, paths for different
ordered pairs may share vertices and arcs.

\Needspace{9\baselineskip}
\defmyproblem{Weighted Directed Arc Connectivity Augmentation}
{A simple digraph $D$, a set $L$ of missing arcs of $D$, a function
$w:L\to\mathbb Q$, and two nonnegative integers $k$ and $\lambda$.}
{$k$}
{Find a set $X\subseteq L$ of minimum weight such that $|X|\le k$
and $D+X$ is $\lambda$-arc-connected, or report that no such set exists.}

\Needspace{9\baselineskip}
\defmyproblem{Weighted Directed Vertex Connectivity Augmentation}
{A simple digraph $D$, a set $L$ of missing arcs of $D$, a function
$w:L\to\mathbb Q$, and two nonnegative integers $k$ and $\lambda$.}
{$k$}
{Find a set $X\subseteq L$ of minimum weight such that $|X|\le k$
and $D+X$ is $\lambda$-vertex-connected, or report that no such set exists.}

For $\lambda=1$, both problems ask us to make $D$ strongly
connected. We allow an arbitrary target $\lambda$ and make no
assumption on the initial connectivity of $D$.

\stephead{Preprocessing.}
We replace $k$ by $\min\{k,|L|\}$. If $\lambda=0$ or $n\le1$, every
set of at most $k$ links is feasible. We return the $k$ cheapest
links of negative weight, or all links of negative weight if
there are fewer than $k$ of them. Indeed, we gain nothing by
adding a link of nonnegative weight, and among sets of a given
size the cheapest links minimize the total weight.

Suppose that $n\ge2$ and $\lambda\ge1$. In either problem, the
$\lambda$ paths from $u$ to $v$ must have distinct first arcs
and distinct last arcs. This is immediate for arc-disjoint paths.
For internally vertex-disjoint paths, two paths sharing the
first arc would share an internal vertex unless that arc is $uv$,
in which case the paths would be identical. The same argument
applies to the last arc. Thus, if some vertex of $D+L$ has
indegree or outdegree less than $\lambda$, we report that there
is no solution. Henceforth, every vertex of $D+L$ has indegree
and outdegree at least $\lambda$. In particular,
$1\le\lambda\le n-1$.

\subsection{Cuts in a digraph}

We first describe the two ways in which a set of links can fail
to meet the required connectivity. For disjoint sets $A,B$ of
vertices of a digraph $H$, let $E_H(A,B)$ denote the set of arcs
of $H$ with tail in $A$ and head in $B$.

\begin{lemma}\label{lem:directed-cuts}
Let $H$ be a simple digraph on $n$ vertices and let
$1\le\lambda\le n-1$. Then the following hold.
\begin{enumerate}
\item $H$ is not $\lambda$-arc-connected if and only if there is
a partition $(A,B)$ of $V(H)$ with $A,B\ne\emptyset$ and
$|E_H(A,B)|<\lambda$.
\item $H$ is not $\lambda$-vertex-connected if and only if there
is a partition $(A,Z,B)$ of $V(H)$ with $A,B\ne\emptyset$,
$|Z|<\lambda$ and $E_H(A,B)=\emptyset$. Here $Z$ may be empty.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first claim, every directed path from $A$ to $B$ uses an
arc of $E_H(A,B)$. Hence a partition as in the claim rules out
$\lambda$ arc-disjoint paths from any vertex of $A$ to any vertex
of $B$. Conversely, suppose there are fewer than $\lambda$
arc-disjoint paths from $u$ to $v$. Give every arc capacity one.
By integrality and flow decomposition, the maximum flow value
equals the maximum number of arc-disjoint paths. The max-flow
min-cut theorem~\cite{ff} gives a cut $(A,B)$ of capacity less
than $\lambda$ with $u\in A$ and $v\in B$, as required.

For the second claim, suppose first that we have a partition
$(A,Z,B)$ as in the claim. Every directed path from a vertex of
$A$ to a vertex of $B$ has an internal vertex in $Z$. Thus at most
$|Z|$ such paths between a fixed pair can be internally
vertex-disjoint.

Conversely, suppose that for some $u,v$ there are fewer than
$\lambda$ internally vertex-disjoint paths from $u$ to $v$.
We first consider the case $uv\notin E(H)$. Split each vertex
$x$ other than $u,v$ into $x^-$ and $x^+$, joined by an arc
$x^-x^+$ of capacity one. Direct the arcs entering $x$ to $x^-$
and those leaving $x$ from $x^+$. Give each original arc capacity
$n$. Every $u$-to-$v$ path uses at least one split vertex.
Consequently, an integral flow of value $r$ gives $r$ internally
vertex-disjoint paths by discarding cycles and decomposing the
flow into unit paths. Conversely, a family of $r$ such paths
gives a flow of value $r$. Thus there is a cut of capacity less
than $\lambda$ separating $u$ from $v$. Only arcs of the form
$x^-x^+$ can leave its source side. Let $Z$ consist of the
corresponding vertices $x$. Then $|Z|<\lambda$ and $v$ is
unreachable from $u$ in $H-Z$, since a path avoiding $Z$ would
give a path avoiding all arcs leaving the source side of the cut.
Let $A$ consist of the vertices reachable from $u$ in $H-Z$ and
let $B=V(H)\setminus(A\cup Z)$. We have $u\in A$, $v\in B$ and
$E_H(A,B)=\emptyset$.

It remains to consider the case $uv\in E(H)$. Then $\lambda\ge2$.
In $H-uv$ there are fewer than $\lambda-1$ internally
vertex-disjoint paths from $u$ to $v$, since we could otherwise
add the one-arc path $uv$ to them. Applying the preceding argument
to $H-uv$ with target $\lambda-1$, we obtain a partition $(A,Z,B)$
with $u\in A$, $v\in B$, $|Z|\le\lambda-2$ and
$E_H(A,B)=\{uv\}$. Since $n\ge\lambda+1$, we have
$|A|+|B|=n-|Z|\ge3$. If $|A|\ge2$, move $u$ from $A$ to $Z$.
Otherwise, move $v$ from $B$ to $Z$. Both $A$ and $B$ remain
nonempty, the new set $Z$ has size at most $\lambda-1$, and
there is no arc from the new $A$ to the new $B$.
\end{proof}

\subsection{A common construction}\label{sec:two-cliques}

We now construct an instance of \WVCA. The construction for
directed vertex connectivity is due to Lando and Nutov~\cite{ln}.
We describe it allowing several copies of each vertex, as we will
need these copies for directed arc connectivity.

For every $v\in V(D)$, choose a positive integer $q_v$ and create
two sets $P_v$ and $R_v$ of $q_v$ vertices each. All these sets
are pairwise disjoint. Put
\[
 P=\bigcup_{v\in V(D)}P_v,\qquad
 R=\bigcup_{v\in V(D)}R_v,\qquad
 Q=\sum_{v\in V(D)}q_v.
\]
Thus $|P|=|R|=Q$. We call the sets $P_v$ and $R_v$ the two
\emph{blocks} of $v$. We form an undirected graph $G$ on
$P\cup R$ by making each of $P$ and $R$ a clique and adding all
edges between $P_v$ and $R_v$ for each $v\in V(D)$.

For every arc $uv\in E(D)\cup L$, choose one edge $\phi(uv)$
between $P_u$ and $R_v$. We call it the \emph{representative}
of $uv$. We specify these choices for the two problems below.
All choices are made before we select any links. Add $\phi(uv)$
to $G$ for every $uv\in E(D)$. These are the only additional
edges of $G$. For $uv\in L$, make $\phi(uv)$ available as a
link of weight $\widehat w(\phi(uv))=w(uv)$.

Since $u\ne v$, the representative of a link is a missing edge
of $G$. The endpoint in $P$ identifies the tail and the endpoint
in $R$ identifies the head. Hence different arcs have different
representatives, even when both $uv$ and $vu$ are present.
For $X\subseteq L$, write $\phi(X)=\{\phi(e)\mid e\in X\}$.
We take $\widehat L=\phi(L)$ as the set of links, keep the budget
$k$ and set the target to $Q+\lambda$. This target is at most
$2Q-1$ since $\lambda\le n-1$ and $Q\ge n$. Every subset of
$\widehat L$ is of the form $\phi(X)$ for a unique $X\subseteq L$,
and we have
\[
 |\phi(X)|=|X| \qquad\text{and}\qquad
 \widehat w(\phi(X))=w(X).
\]

\Needspace{15\baselineskip}
It remains to see when $G+\phi(X)$ is $(Q+\lambda)$-vertex-connected.
To separate the two cliques, we must delete at least one entire
block of each vertex $v$. We show how to account for the vertices
deleted in addition to these $Q$ vertices.

\begin{lemma}\label{lem:directed-blocks}
Let $X\subseteq L$ and let $C$ be a set of vertices whose deletion
leaves two vertices of $G+\phi(X)$ in different components. Put
\[
 A=\{v\in V(D)\mid P_v\setminus C\ne\emptyset\},\qquad
 B=\{v\in V(D)\mid R_v\setminus C\ne\emptyset\}
\]
and $Z=V(D)\setminus(A\cup B)$. Then $A$ and $B$ are disjoint
and nonempty. Let $S$ consist of the vertices of $C$ in blocks
that still have a vertex outside $C$. Then
\[
 |C|=Q+\sum_{v\in Z}q_v+|S|.
\]
Moreover, the representative of each arc in $E_{D+X}(A,B)$ has
an endpoint in $S$.
\end{lemma}

\begin{proof}
Since $P$ and $R$ are cliques, both $P\setminus C$ and
$R\setminus C$ must be nonempty and there can be no edge between
them. Thus $A$ and $B$ are nonempty. If some $v$ belonged to
both, a surviving vertex of $P_v$ would be adjacent to a
surviving vertex of $R_v$. Hence $A\cap B=\emptyset$.

For $v\in A$ we have $R_v\subseteq C$, and for $v\in B$ we
have $P_v\subseteq C$. For $v\in Z$ both blocks are contained
in $C$. Counting the vertices in the blocks contained in $C$
gives $\sum_{v\in A\cup B}q_v+2\sum_{v\in Z}q_v
=Q+\sum_{v\in Z}q_v$. All remaining vertices of $C$ belong
to $S$. Finally, for an arc $uv\in E_{D+X}(A,B)$, both $P_u$
and $R_v$ have surviving vertices. The edge $\phi(uv)$ cannot
survive, so at least one of its endpoints belongs to $S$.
\end{proof}

\subsection{Directed vertex connectivity}

For each $v\in V(D)$, put $q_v=1$. Thus $Q=n$ and there is a
unique choice for each representative. In this case a block
either survives or is deleted in its entirety.

\begin{corollary}\label{cor:directed-vertex}
\WDVCA\ can be solved by a deterministic algorithm in time
$2^{O(k^2)}N^{O(1)}$.
\end{corollary}

\begin{proof}
Fix $X\subseteq L$. We show that $D+X$ is
$\lambda$-vertex-connected if and only if $G+\phi(X)$ is
$(n+\lambda)$-vertex-connected.

Suppose first that $D+X$ is not $\lambda$-vertex-connected.
By Lemma~\ref{lem:directed-cuts}, there is a partition $(A,Z,B)$
of $V(D)$ such that $A$ and $B$ are nonempty, $|Z|<\lambda$
and there is no arc of $D+X$ from $A$ to $B$. Delete $P_v$ for
every $v\notin A$ and $R_v$ for every $v\notin B$. We delete
one vertex for each $v\in A\cup B$ and two for each $v\in Z$,
giving $n+|Z|<n+\lambda$ deletions. Each clique has a surviving
vertex. Since $A\cap B=\emptyset$, the only possible edges
between the surviving parts are representatives of arcs from
$A$ to $B$. There are no such arcs. Thus the deletions
disconnect $G+\phi(X)$.

Conversely, suppose that deleting a set $C$ of fewer than
$n+\lambda$ vertices disconnects $G+\phi(X)$. Let $A,Z,B,S$
be as in Lemma~\ref{lem:directed-blocks}. Since each block has
size one, $S=\emptyset$. Thus $|C|=n+|Z|$, giving $|Z|<\lambda$.
Also, there is no arc from $A$ to $B$ in $D+X$ since its
representative would have to meet $S$. As $A$ and $B$ are
nonempty, Lemma~\ref{lem:directed-cuts} implies that $D+X$ is
not $\lambda$-vertex-connected. This proves the equivalence.

We apply Theorem~\ref{thm:vertex} to
$(G,\widehat L,\widehat w,k,n+\lambda)$. If it reports that
there is no solution, the equivalence shows that the directed
instance has no solution either. Otherwise, we replace each
returned link by the arc it represents. The resulting set is
feasible and has the same size and weight. A cheaper feasible
set of at most $k$ arcs would give a cheaper feasible set of
at most $k$ undirected links, contradicting optimality.

The graph $G$ has $2n$ vertices and $O(n^2)$ edges. We copy the
weights without changing their encoding. Thus the reduction
takes polynomial time and the new input has length $N^{O(1)}$.
Since the budget remains $k$, Theorem~\ref{thm:vertex} gives
the claimed running time.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Directed arc connectivity}

Suppose that $uv$ and $uz$ are two arcs leaving a set $A$.
In the preceding construction, deleting the single vertex of
$P_u$ removes the representatives of both arcs. To count each
arc leaving $A$ separately, we want their representatives to
have distinct endpoints. We also want to rule out the possibility
that a separator of size less than $Q+\lambda$ contains both
blocks of a vertex.

For each $v\in V(D)$, let $d^+_{D+L}(v)$ and $d^-_{D+L}(v)$
denote its outdegree and indegree in $D+L$, respectively. Set
\[
 q_v=\max\{d^+_{D+L}(v),d^-_{D+L}(v)\}.
\]
By preprocessing, $q_v\ge\lambda$. Assign a distinct vertex of
$P_v$ to each arc leaving $v$ in $D+L$, and a distinct vertex
of $R_v$ to each arc entering $v$ in $D+L$. For each arc $uv$,
let $\phi(uv)$ join the vertex assigned to it in $P_u$ to the
vertex assigned to it in $R_v$. Thus the representatives of
\emph{all} arcs of $D+L$ form a matching. In particular, this
holds for the representatives of the arcs of $D+X$ for every
choice of $X\subseteq L$.

For example, let $D$ be the directed cycle $u,v,z,u$, let
$L=\{uz,vu,zv\}$ and let $\lambda=2$. Each vertex of $D+L$ has
indegree and outdegree two. Thus $q_u=q_v=q_z=2$. To obtain two
arc-disjoint paths from $u$ to $z$, we have to select $uz$.
Figure~\ref{fig:directed-copies} shows how the copies of $u$
allow us to count $uv$ and $uz$ separately.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  dig/.style={circle,draw=baseblue,fill=white,inner sep=1pt,minimum size=15pt},
  copy/.style={circle,draw=baseblue,fill=white,inner sep=0pt,minimum size=6pt},
  block/.style={draw=baseblue!60,fill=baseblue!6,rounded corners=4pt},
  given/.style={draw=baseblue,thick},
  link/.style={draw=added,thick,dashed}]
\node[dig] (u) at (0,0) {$u$};
\node[dig] (v) at (2.05,.82) {$v$};
\node[dig] (z) at (2.05,-.82) {$z$};
\draw[given,-{Stealth}] (u)--(v);
\draw[given,-{Stealth}] (v)--(z);
\draw[given,-{Stealth}] (z)--(u);
\draw[link,-{Stealth}] (u) to[bend right=39] (z);
\node at (1.025,-1.75) {The digraph and the link};
\begin{scope}[shift={(4.32,0)}]
  \foreach \x/\y/\id in {0/0/a,2.05/.82/b,2.05/-.82/c}{
    \draw[block] (\x-.25,\y-.25) rectangle (\x+.25,\y+.25);
    \node[copy] (\id) at (\x,\y) {};}
  \draw[given] (a)--(b);
  \draw[link] (a)--(c);
  \node[left] at (-.26,0) {$P_u$};
  \node[right] at (2.31,.82) {$R_v$};
  \node[right] at (2.31,-.82) {$R_z$};
  \node at (1.025,-1.75) {Vertex connectivity};
\end{scope}
\begin{scope}[shift={(8.87,0)}]
  \draw[block] (-.25,-.87) rectangle (.25,.87);
  \draw[block] (1.8,.36) rectangle (2.3,1.28);
  \draw[block] (1.8,-1.28) rectangle (2.3,-.36);
  \node[copy] (d) at (0,.62) {};
  \node[copy] (e) at (0,-.62) {};
  \node[copy] (f) at (2.05,.62) {};
  \node[copy] at (2.05,1.02) {};
  \node[copy] (g) at (2.05,-.62) {};
  \node[copy] at (2.05,-1.02) {};
  \draw[given] (d)--(f);
  \draw[link] (e)--(g);
  \node[left] at (-.26,0) {$P_u$};
  \node[right] at (2.31,.82) {$R_v$};
  \node[right] at (2.31,-.82) {$R_z$};
  \node at (1.025,-1.75) {Arc connectivity};
\end{scope}
\end{tikzpicture}
\caption{Of the three available links, we show only $uz$ (dashed).
The middle and right drawings show the blocks $P_u,R_v,R_z$ and
the representatives of $uv$ and $uz$. In the middle they share
an endpoint in $P_u$. On the right they are disjoint.}
\label{fig:directed-copies}
\end{figure}

\begin{corollary}\label{cor:directed-arc}
\WDACA\ can be solved by a deterministic algorithm in time
$2^{O(k^2)}N^{O(1)}$.
\end{corollary}

\begin{proof}
Fix $X\subseteq L$. We show that $D+X$ is $\lambda$-arc-connected
if and only if $G+\phi(X)$ is $(Q+\lambda)$-vertex-connected.

Suppose first that $D+X$ is not $\lambda$-arc-connected.
By Lemma~\ref{lem:directed-cuts}, there is a partition $(A,B)$
of $V(D)$ into two nonempty sets such that
$t=|E_{D+X}(A,B)|<\lambda$. Delete $R_v$ for each $v\in A$
and $P_v$ for each $v\in B$. This deletes exactly $Q$ vertices.
The edges remaining between the two cliques are precisely the
representatives of the $t$ arcs from $A$ to $B$ in $D+X$.

For each of these $t$ edges, delete its endpoint in $P$. These
endpoints are distinct, so the total number of deletions is
$Q+t<Q+\lambda$. For each $v\in A$, at least one vertex of
$P_v$ survives since $q_v\ge\lambda>t$. For each $v\in B$,
all vertices of $R_v$ survive. Thus both cliques have surviving
vertices and there is no edge between their surviving parts.
Consequently, $G+\phi(X)$ is not $(Q+\lambda)$-vertex-connected.

Conversely, suppose that deleting a set $C$ of fewer than
$Q+\lambda$ vertices disconnects $G+\phi(X)$. By
Lemma~\ref{lem:directed-blocks}, we obtain disjoint nonempty
sets $A,B$ and sets $Z,S$ satisfying
\[
 \sum_{v\in Z}q_v+|S|=|C|-Q<\lambda.
\]
Since $q_v\ge\lambda$ for every $v$, we have $Z=\emptyset$.
Thus $(A,B)$ is a partition of $V(D)$. The representative of
each arc of $D+X$ from $A$ to $B$ has an endpoint in $S$.
Since the representatives form a matching, different arcs
require different vertices of $S$. Hence
$|E_{D+X}(A,B)|\le |S|<\lambda$. By
Lemma~\ref{lem:directed-cuts}, $D+X$ is not
$\lambda$-arc-connected. This proves the equivalence.

We apply Theorem~\ref{thm:vertex} to
$(G,\widehat L,\widehat w,k,Q+\lambda)$. The equivalence and
the bijection $X\mapsto\phi(X)$ show that either both instances
are infeasible or replacing the links of an optimum undirected
solution by the arcs they represent gives an optimum directed
solution. Indeed, the bijection preserves feasibility, cardinality
and total weight in both directions.

It remains to bound the size of the constructed instance. We have
\[
 Q=\sum_{v\in V(D)}q_v
 \le\sum_{v\in V(D)}\bigl(d^+_{D+L}(v)+d^-_{D+L}(v)\bigr)
 =2\bigl(|E(D)|+|L|\bigr).
\]
The graph $G$ has $2Q$ vertices and $O(Q^2)$ edges. The links
retain their original weights and the target is at most $2Q-1$.
The construction therefore takes polynomial time and the new
input has length $N^{O(1)}$. The budget is still $k$, so the
total running time is $2^{O(k^2)}N^{O(1)}$.
\end{proof}

\Needspace{12\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{History}
\section*{History}

Our first algorithm for \WECA\ ran in time
$2^{O(k^2\log k)}N^{O(1)}$. We tried to find one link of an
optimum solution and branch on its choice. For one endpoint we
used minimum cuts. For the other endpoint we used a linear program
with one layer for each unit of the remaining budget.

The main difficulty was to bound the number of links on which
we had to branch. In the analysis, a group could allow several
different links to be deleted. Each deletion led to a group in
the next layer. We kept one choice at each step and obtained a
forest. Comparing the sets of links at the
roots allowed us to count the other choices using the differences
between these sets. We could then use a constant ratio between
successive layer coefficients. This improved the running time
to $2^{O(k^2)}N^{O(1)}$.

We next considered \WVCA. After splitting the vertices, two
different links could require the same input. We needed to
distinguish the links in the counting argument and pay only
once for that input in the cut. This led to the request
coordinates in Section~\ref{sec:lp}. The proof of
Theorem~\ref{thm:vertex} uses this modification of the earlier
edge connectivity algorithm.

Could we match the running time of Korhonen and Thorup~\cite{kt}
for unweighted edge connectivity? For the edge problem we
changed the way we choose the links. We first guess where all
their endpoints lie in a decomposition of a Gomory--Hu tree.
The key was to use a guessed order to obtain sufficient
inequalities without having to enforce the order itself.
This led to the interval covers of Section~\ref{sec:cover}
and the $2^{O(k\log k)}N^{O(1)}$-time algorithm of
Theorem~\ref{thm:edge}. We have not yet been able to match 
the same running time for \WVCA.

\Needspace{10\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{AI Statement}
\section*{Acknowledgements}
The author is deeply grateful to Saket Saurabh, Bart Jansen,
Mark de Berg, Venkatesh Raman, Pranabendu Misra, and Roohani Sharma
for introducing him to several beautiful ideas and techniques in
the study of cuts and connectivity in graphs. Their teaching/discussions
sparked a lasting fascination with the subject. The author is also
grateful to D\'aniel Marx for his video lecture on important
separators, which the author has revisited many times over the
years to deepen his understanding of this beautiful concept.

When the paper of Korhonen and Thorup~\cite{kt} first appeared
on arXiv, the author was particularly struck by the simplicity
and elegance of the ideas underlying their results. The open
questions raised in their paper have occupied his thoughts
ever since. 
The author would also like to thank Mohit Garg, Pratik Shastri,
and Arpan Sadhukhan for several insightful discussions about
his early ideas for tackling these questions. Although the
approaches explored in those discussions were quite different
from those that eventually led to the results in this paper,
the author greatly enjoyed these conversations.

\Needspace{10\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{AI Statement}
\section*{AI Statement}
We used \mbox{OpenAI Codex Astra 6.3} extensively to develop the
proofs of our main results. It also contributed substantially to
drafting this paper and incorporated our feedback and suggestions
over several rounds of revision. A thorough human review of the 
mathematical arguments and proofs is currently underway. 
Upon completion of this review, we intend to ensure a complete 
understanding of the arguments and further simplify and clarify 
the presentation.

\Needspace{12\baselineskip}
\phantomsection

\end{document}